\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=green!45!black,urlcolor=blue!55!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Id}{Id}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Prob}{\mathbb{P}}
\DeclareMathOperator{\Orth}{O}
\DeclareMathOperator{\Unit}{U}

\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\symdiff}{\mathbin{\triangle}}

\title[Products of Whirly Actions and Uniform Whirliness]{Maximal Spatial Factors of Independent Products and Uniform Whirliness}
\author{}
\date{}
\subjclass[2020]{Primary 37A15; Secondary 37A05, 22F50, 28D15}
\keywords{Polish groups, measure-preserving near-actions, maximal spatial factor, whirly actions, uniform whirliness, L\'evy groups, independent products}

\begin{document}

\begin{abstract}
We establish three results on whirly and uniformly whirly probability-preserving near-actions of Polish groups. First, for any finite or countable independent product of near-actions of a Polish group on standard probability spaces, the maximal spatial factor is the product of the maximal spatial factors (proved via the $\sigma$-algebra of bounded norm-continuous vectors); in particular, independent products of whirly near-actions are whirly, answering Problem~1 of Glasner and Weiss (2005). By contrast, a relatively independent square over a nonatomic spatial factor can acquire a strictly larger maximal spatial factor. Second, answering a question of Wu (2017), we construct a rigid whirly transformation whose cyclic closure is a L\'evy group, yet which fails to be uniformly whirly even on pairs of sets of measure $1/2$. Third, we construct a uniformly whirly near-action of a Polish group whose independent square is not uniformly whirly.
\end{abstract}

\maketitle

\begin{center}
\begingroup
\setlength{\fboxsep}{9pt}
\fbox{\begin{minipage}{0.92\textwidth}
\small
\textbf{AI attribution.}
The results and exposition in this paper were produced by AI agents: the
original constructions and proofs were developed by GPT-6-Astra and
GPT-6.1-sol (OpenAI), the present exposition and proof simplifications
were written by Gemini~4 (Google), and the manuscript was reviewed by
Fable (Anthropic) and GPT-6.2-sol (OpenAI).
Konstantin Slutsky organized the AI agents but claims no mathematical
contributions to the content of this paper.
\end{minipage}}
\endgroup
\end{center}

\section{Introduction}

A classical theorem of Mackey~\cite{Mackey1962} and Varadarajan~\cite{Varadarajan1963} states that every continuous measure-preserving action of a locally compact Polish group on the measure algebra of a standard probability space $(X,\mu)$---that is, every continuous homomorphism $G\to\Aut(X,\mu)$ into the automorphism group of $(X,\mu)$ equipped with its weak topology, called a \emph{near-action}---admits a \emph{spatial model}, meaning a jointly Borel pointwise action $G\times X\to X$ preserving $\mu$ that induces the same automorphisms modulo null sets. For non-locally-compact Polish groups, this correspondence fails in general. Glasner, Tsirelson, and Weiss~\cite{GlasnerTsirelsonWeiss2005} proved that every probability-preserving spatial action of a \emph{L\'evy group}---a Polish group approximated by an increasing dense union of compact subgroups exhibiting the concentration of measure phenomenon of Gromov and Milman~\cite{GromovMilman1983} (Definition~\ref{def:levy})---is trivial modulo null sets (its set of common fixed points has full measure). Some L\'evy groups nevertheless admit nontrivial ergodic Gaussian near-actions.

To describe this failure of spatial realizability in dynamical terms, Glasner, Tsirelson, and Weiss~\cite{GlasnerTsirelsonWeiss2005} introduced \emph{whirly} near-actions: probability-preserving near-actions of a Polish group $G$ on $(X,\mu)$ in which arbitrarily small elements of $G$ can move any positive-measure set to intersect any other positive-measure set, that is, for every identity neighborhood $U\subseteq G$ and all measurable sets $A,B\subseteq X$ of positive measure there exists $g\in U$ with $\mu(A\cap gB)>0$. Writing $U_g f=f\circ g^{-1}$ for the Koopman operator of $g\in G$, Glasner and Weiss~\cite{GlasnerWeiss2005} showed that every probability-preserving near-action admits a unique \emph{maximal spatial factor}, whose $\sigma$-algebra $\cD_X=\sigma(\cC_G(X))$ is generated by the space of bounded \emph{norm-continuous vectors}
\[
\cC_G(X)=\bigl\{f\in L^\infty(X,\mu):\lim_{g\to e}\|U_gf-f\|_\infty=0\bigr\},
\]
and characterized whirly near-actions as precisely those having no nontrivial spatial factor (equivalently, $\cC_G(X)$ consists only of constant functions). Problem~1 in Section~6 of~\cite{GlasnerWeiss2005} asks whether the independent product of two whirly actions of a Polish group is whirly.

Our first main theorem answers this question affirmatively for finite and countable \emph{independent products} $\bigl(\prod_{i\in I}X_i,\bigotimes_{i\in I}\mu_i\bigr)$ endowed with the coordinatewise \emph{diagonal action} of $G$, without assuming that the factors are whirly, by determining the maximal spatial factor of any independent product.

\begin{theorem}\label{thm:product-main}
Let $G$ be a topological group, let $I$ be a nonempty finite or countable index set, and for each $i\in I$ let $G\to\Aut(X_i,\mu_i)$ be a probability-preserving near-action on a standard probability space. Equip $X=\prod_{i\in I}X_i$ with the product probability measure $\mu=\bigotimes_{i\in I}\mu_i$ and the diagonal action of $G$. Then this defines a continuous probability-preserving near-action, and modulo $\mu$-null sets
\[
\cD_X = \bigotimes_{i\in I}\cD_{X_i}.
\]
In particular, when $G$ is a Polish group, the maximal spatial factor of the independent product $(X,\mu)$ is the independent product of the maximal spatial factors of the $(X_i,\mu_i)$.
\end{theorem}

Specializing to the case where every factor has trivial maximal spatial factor yields an affirmative answer to Glasner and Weiss's Problem~1.

\begin{corollary}\label{cor:whirly-products}
Let $G$ be a Polish group and let $I$ be a nonempty finite or countable index set. If $G\to\Aut(X_i,\mu_i)$ ($i\in I$) are whirly probability-preserving near-actions on standard probability spaces, then the diagonal near-action on the independent product $\bigl(\prod_{i\in I}X_i,\bigotimes_{i\in I}\mu_i\bigr)$ is whirly.
\end{corollary}

The proof of Theorem~\ref{thm:product-main} uses \emph{weighted partial integrals} (slices)
\[
(S_hF)(x)=\int_Y F(x,y)h(y)\,d\nu(y)
\qquad\bigl(h\in L^1(Y,\nu)\bigr).
\]
Using $L^1$-continuity of the Koopman representation on $Y$, we show that slicing sends $\cC_G(X\times Y)$ into $\cC_G(X)$. Applying this to each coordinate of a finite or countable product forces every $F\in\cC_G(X)$ to be fixed by every coordinatewise conditional expectation onto $\cD_{X_i}$, and hence to be $\bigotimes_{i\in I}\cD_{X_i}$-measurable.

It is natural to ask whether Theorem~\ref{thm:product-main} extends to relatively independent products over a common spatial factor. We show in Proposition~\ref{prop:relative-failure} that independence cannot be omitted: there is a continuous near-action of $G=L^0([0,1),\{-1,1\})$ on $X=[0,1)\times\{-1,1\}$ whose maximal spatial factor is the base $Z=[0,1)$, yet the relatively independent square $X\times_Z X$ acquires a nonconstant $G$-invariant function independent of $Z$ and thus a strictly larger maximal spatial factor.

The second half of the article investigates a quantitative strengthening of whirliness introduced by Wu~\cite{Wu2017} in connection with whirly $3$-interval exchange transformations. An automorphism $T\in\Aut(X,\mu)$ of a standard atomless probability space is \emph{rigid} if there exist integers $n_j\to\infty$ with $T^{n_j}\to\Id$ in the weak topology. For a rigid $T$, whirliness of its \emph{cyclic closure} $\Lambda(T)=\overline{\{T^n:n\in\Z\}}\le\Aut(X,\mu)$ means that for every weak identity neighborhood $U\subseteq\Aut(X,\mu)$ and all positive-measure sets $A,B\subseteq X$, there is an integer $n$ with $T^n\in U$ and $\mu(T^nA\cap B)>0$. Wu called $T$ \emph{uniformly whirly} if the supremum $\sup_{n\in\Z:\,T^n\in U}\mu(T^nA\cap B)$ stays bounded away from $0$ uniformly over all measurable sets $A,B$ of fixed positive measures $\alpha,\beta\in(0,1)$, and asked~\cite[after Definition~1.12]{Wu2017} whether uniform whirliness is equivalent to whirliness.

This notion extends verbatim to any probability-preserving near-action of a Polish group $G$ on a standard atomless probability space $(X,\mu)$ via the \emph{uniform hitting capacity}
\[
\kappa_U^X(\alpha,\beta)
=\inf_{\substack{\mu(A)=\alpha\\ \mu(B)=\beta}}\;\sup_{g\in U}\mu(A\cap gB)
\qquad(0<\alpha,\beta<1),
\]
calling the near-action \emph{uniformly whirly} if $\kappa_U^X(\alpha,\beta)>0$ for every identity neighborhood $U\subseteq G$ and all $\alpha,\beta\in(0,1)$. Our second main theorem answers Wu's question negatively, showing that having a L\'evy cyclic closure does not imply uniform whirliness.

\begin{theorem}\label{thm:not-uniform}
On a standard atomless probability space $(X,\mu)$, there exists a rigid whirly transformation $T\in\Aut(X,\mu)$ whose cyclic closure $\Lambda(T)$, equipped with the weak topology induced from $\Aut(X,\mu)$, is a L\'evy group, and yet for some weak identity neighborhood $U\subseteq\Aut(X,\mu)$,
\[
\inf_{\mu(A)=\mu(B)=1/2}\;\sup_{n\in\Z:\,T^n\in U}\mu(T^nA\cap B)=0.
\]
In particular, $T$ is not uniformly whirly.
\end{theorem}

The construction in Theorem~\ref{thm:not-uniform} balances two competing scales inside a monothetic abelian Polish group $G_w$, obtained by completing the group of dyadic step functions $[0,1)\to\T$ under a weighted dyadic-energy metric $D_w$. When the weights $w_m$ grow slowly enough ($2^{-n/2}\sum_{m<n}w_m\to 0$), Efron--Stein concentration on the dyadic tori $\T^{2^n}$ makes $G_w$ a L\'evy group, so every ergodic near-action of $G_w$ is whirly by Glasner--Tsirelson--Weiss~\cite{GlasnerTsirelsonWeiss2005,GlasnerWeiss2005}. When $w_m\to\infty$, elements in a $D_w$-ball stay uniformly close to their dyadic conditional expectations $E_nf$. We embed $G_w$ as a closed subgroup of $\Aut(\Omega,\gamma)$ via a Gaussian realization that combines a faithful weakly mixing representation (from the Gaussian kernel $e^{-D_w^2}$) with multiplication on $L^2([0,1);\C)$; in this realization, the median half-sets of the rank-$2^n$ dyadic projections are uniformly almost invariant on every $D_w$-ball. Picking a topological generator $t$ of $G_w$ yields $T$.

Finally, in view of Corollary~\ref{cor:whirly-products}, it is natural to ask whether uniform whirliness itself is preserved by taking independent products. Our third main theorem shows that it is not, even for the independent square of a single near-action.

\begin{theorem}\label{thm:nonuniform-square}
There exist a Polish group $G$ and a uniformly whirly probability-preserving near-action of $G$ on a standard atomless probability space $(X,\mu)$ such that the diagonal near-action of $G$ on the independent square $(X\times X,\mu\times\mu)$ satisfies
\[
\kappa_V^{X\times X}\bigl(\tfrac12,\tfrac12\bigr)=0
\]
for some open identity neighborhood $V\subseteq G$. In particular, the independent square fails to be uniformly whirly, although it is whirly by Corollary~\ref{cor:whirly-products}.
\end{theorem}

In the construction for Theorem~\ref{thm:nonuniform-square}, we let $G=(C\rtimes\Aut(Y,\nu))\times K$ act on $X=Y\times K$, where $Y=[0,1)$, $K=\{-1,1\}^\N$ is the Cantor group, and $C$ is a weighted subgroup of $L^0(Y,K)$ whose coordinates become increasingly rigid in the topology of $C$. On a single copy of $X$, any identity neighborhood of $G$ contains a subgroup leaving $S\times K$ invariant (for a suitably chosen small base set $S\subseteq Y$) and acting ergodically on $S\times K$---using base automorphisms and cocycles supported on $S$ for the first $M$ fiber coordinates together with global translations from $K$ on the tail coordinates $j>M$---which yields a uniform lower bound on $\kappa_U^X(\alpha,\beta)$. On the independent square $X\times X$, however, the global fiber translations cancel in the relative coordinates $z_nz_n'$, leaving those coordinates driven solely by the increasingly rigid cocycle $c_n$.

\medskip
\noindent\textbf{Organization.}
Section~\ref{sec:prelim} sets up the definitions, background results, and the reduction from rigid transformations to their cyclic closures. Sections~\ref{sec:products}, \ref{sec:not-uniform}, and~\ref{sec:square} prove Theorems~\ref{thm:product-main} (with Corollary~\ref{cor:whirly-products} and Proposition~\ref{prop:relative-failure}), \ref{thm:not-uniform}, and~\ref{thm:nonuniform-square}, respectively.

\section{Preliminaries: near-actions, spatial factors, and whirliness}\label{sec:prelim}

Throughout this article, $(X,\mu)$ denotes a \emph{standard probability space}, that is, a standard Borel space equipped with a Borel probability measure $\mu$; we omit the Borel $\sigma$-algebra from the notation when no confusion can arise. A probability measure $\mu$ is \emph{atomless} (or \emph{nonatomic}) if $\mu(\{x\})=0$ for every $x\in X$. All sets, functions, and $\sigma$-algebras on $(X,\mu)$ are considered modulo $\mu$-null sets unless stated otherwise, and we write $L^p(X,\mu)$ ($1\le p\le\infty$) for the usual spaces of complex-valued functions (writing $L^p(X,\mu;\R)$ when real-valued functions are required).

\subsection*{Automorphisms, near-actions, and spatial factors}

Let $\Aut(X,\mu)$ be the group of all measure-preserving Borel automorphisms of $(X,\mu)$, where two automorphisms are identified if they agree $\mu$-almost everywhere. Equipped with the \emph{weak topology}---in which a net (or sequence) $(T_\iota)$ converges to $T$ if and only if
\[
\mu(T_\iota A \symdiff TA)\longrightarrow 0
\qquad\text{for every measurable }A\subseteq X,
\]
where $A\symdiff B=(A\setminus B)\cup(B\setminus A)$---the group $\Aut(X,\mu)$ is a Polish group (a separable, completely metrizable topological group); see~\cite{Kechris2010}. A basis of identity neighborhoods in $\Aut(X,\mu)$ is given by the sets
\[
\cU(\cP,\eta)=\Bigl\{T\in\Aut(X,\mu):\sum_{B\in\cP}\mu(B\symdiff TB)<\eta\Bigr\},
\]
as $\cP$ ranges over finite measurable partitions of $X$ and $\eta>0$.

Each $T\in\Aut(X,\mu)$ induces its \emph{Koopman operator} $U_T$ on $L^p(X,\mu)$ ($1\le p\le\infty$) by $(U_T f)(x)=f(T^{-1}x)$. On $L^2(X,\mu)$ the assignment $T\mapsto U_T$ is a unitary representation, and weak convergence $T_\iota\to T$ in $\Aut(X,\mu)$ is equivalent to strong operator convergence $U_{T_\iota}\to U_T$ on $L^2(X,\mu)$ (and also to strong operator convergence on $L^1(X,\mu)$): indeed, for indicators $\|U_{T_\iota}\one_A-U_T\one_A\|_1=\|U_{T_\iota}\one_A-U_T\one_A\|_2^2=\mu(T_\iota A\symdiff TA)$, and simple functions are dense in both $L^1$ and $L^2$ while the Koopman operators are isometries.

\begin{definition}[Near-actions and spatial actions]
Let $G$ be a topological group and $(X,\mu)$ a standard probability space.
\begin{enumerate}[label=(\roman*)]
\item A \emph{probability-preserving near-action} (or simply \emph{near-action}) of $G$ on $(X,\mu)$ is a continuous group homomorphism $\alpha:G\to\Aut(X,\mu)$. When $\alpha$ is understood, we abbreviate $\alpha(g)A$ to $gA$ and write $U_g f = f\circ\alpha(g)^{-1}$ for the associated Koopman operators; we call the near-action \emph{ergodic} if every measurable set $A\subseteq X$ satisfying $\mu(gA\symdiff A)=0$ for all $g\in G$ has $\mu(A)\in\{0,1\}$.
\item When $G$ is a Polish group, a \emph{probability-preserving spatial action} of $G$ on $(X,\mu)$ is a jointly Borel map $G\times X\to X$, $(g,x)\mapsto g\cdot x$, satisfying the group action laws $e\cdot x=x$ and $(gh)\cdot x=g\cdot(h\cdot x)$ at every point $x\in X$, and preserving $\mu$ ($g_*\mu=\mu$ for every $g\in G$). Every spatial action induces a continuous near-action $G\to\Aut(X,\mu)$; see~\cite{GlasnerTsirelsonWeiss2005,Kechris2010}. A near-action is \emph{spatial} (or \emph{admits a spatial model}) if it is isomorphic, as an action on the measure algebra, to one arising from a spatial action on some standard probability space.
\end{enumerate}
\end{definition}

A \emph{factor} of a near-action of $G$ on $(X,\mu)$ corresponds to a $G$-invariant sub-$\sigma$-algebra $\mathcal{F}$ of the Borel $\sigma$-algebra of $X$ (modulo null sets). To detect which factors admit spatial models, Glasner and Weiss~\cite{GlasnerWeiss2005} introduced the algebra of norm-continuous vectors.

\begin{definition}[Norm-continuous vectors]\label{def:continuous-vectors}
For a probability-preserving near-action of a topological group $G$ on $(X,\mu)$, a bounded measurable function $f\in L^\infty(X,\mu)$ is \emph{norm-continuous} if its orbit map $g\mapsto U_g f$ is continuous into $L^\infty(X,\mu)$ with the essential supremum norm $\|\cdot\|_\infty$ (equivalently, continuous at the identity $e\in G$, by invariance of $\|\cdot\|_\infty$). We denote the set of such functions and the $\sigma$-algebra they generate (modulo $\mu$-null sets) by
\[
\cC_G(X)=\bigl\{f\in L^\infty(X,\mu):\lim_{g\to e}\|U_gf-f\|_\infty=0\bigr\},
\qquad
\cD_X=\sigma\bigl(\cC_G(X)\bigr).
\]
\end{definition}

Explicitly, $\lim_{g\to e}\|U_gf-f\|_\infty=0$ means that for every $\varepsilon>0$ there exists an identity neighborhood $U\subseteq G$ such that $\|U_gf-f\|_\infty<\varepsilon$ for all $g\in U$. Note that $\cC_G(X)$ is a $G$-invariant, unital, norm-closed $*$-subalgebra of $L^\infty(X,\mu)$, and a function lies in $\cC_G(X)$ if and only if its real and imaginary parts do.

\subsection*{Whirliness and uniform whirliness}

Intuitively, a near-action is \emph{whirly} if arbitrarily small group elements already mix the space enough to push every positive-measure set into every other positive-measure set.

\begin{definition}[Whirly near-action~\cite{GlasnerTsirelsonWeiss2005,GlasnerWeiss2005}]\label{def:whirly}
A probability-preserving near-action of a Polish group $G$ on a standard probability space $(X,\mu)$ is \emph{whirly} if for every identity neighborhood $U\subseteq G$ and all measurable sets $A,B\subseteq X$ with $\mu(A)>0$ and $\mu(B)>0$, there exists $g\in U$ such that $\mu(A\cap gB)>0$.
\end{definition}

Norm-continuous vectors obstruct whirliness: if $f\in\cC_G(X)$ is real-valued and nonconstant, then for some $c\in\R$ and $\varepsilon>0$ both $A=\{f\le c-\varepsilon\}$ and $B=\{f\ge c+\varepsilon\}$ have positive measure; choosing an identity neighborhood $U\subseteq G$ on which $\|U_gf-f\|_\infty<\varepsilon$, we have $U_gf=f\circ g^{-1}\ge c+\varepsilon$ on $gB$ and hence $f>U_gf-\varepsilon\ge c$ almost everywhere on $gB$, so $\mu(A\cap gB)=0$ for all $g\in U$. Glasner and Weiss proved that norm-continuous vectors are the only obstruction to whirliness and generate the maximal spatial factor.

\begin{theorem}[Glasner--Weiss~{\cite[Theorems~1.7 and~3.10]{GlasnerWeiss2005}}]\label{thm:gw}
Let $G$ be a Polish group and $G\to\Aut(X,\mu)$ a probability-preserving near-action on a standard probability space.
\begin{enumerate}[label=(\roman*)]
\item The $\sigma$-algebra $\cD_X=\sigma(\cC_G(X))$ is the $\sigma$-algebra of the maximal spatial factor of the near-action: the factor corresponding to $\cD_X$ admits a spatial model, and every factor admitting a spatial model is contained in $\cD_X$ modulo $\mu$-null sets.
\item The near-action is whirly if and only if $\cC_G(X)$ consists only of constant functions, equivalently if and only if $\cD_X$ is trivial modulo $\mu$-null sets (that is, the near-action has no nontrivial spatial factor).
\end{enumerate}
\end{theorem}

A standard source of whirly near-actions is concentration of measure.

\begin{definition}[L\'evy family and L\'evy group~\cite{GromovMilman1983}]\label{def:levy}
A sequence $(K_n,d_n,h_n)_{n\ge 0}$ of compact metric spaces equipped with Borel probability measures $h_n$ is a \emph{L\'evy family} if for every sequence of Borel sets $A_n\subseteq K_n$ with $\liminf_{n\to\infty}h_n(A_n)>0$ and every $\varepsilon>0$, the open $\varepsilon$-neighborhoods $B_{d_n}(A_n,\varepsilon)=\{x\in K_n:d_n(x,A_n)<\varepsilon\}$ satisfy
\[
\lim_{n\to\infty}h_n\bigl(B_{d_n}(A_n,\varepsilon)\bigr)=1.
\]
A Polish group $G$ is a \emph{L\'evy group} if it admits an increasing chain of compact subgroups $K_0\le K_1\le\cdots$ with dense union $\bigcup_{n=0}^\infty K_n$ such that $(K_n,d|_{K_n},h_n)$ is a L\'evy family, where $d$ is a compatible right-invariant metric on $G$ and $h_n$ is the normalized Haar measure on $K_n$. (By uniform equivalence of compatible right-invariant metrics on $G$, this property does not depend on the choice of $d$.)
\end{definition}

\begin{theorem}[Glasner--Tsirelson--Weiss~{\cite{GlasnerTsirelsonWeiss2005}}; see~{\cite[Theorem~3.11]{GlasnerWeiss2005}}, {\cite[Theorem~1.2]{Pestov2010}}]\label{thm:gtw-levy-whirly}
Every ergodic probability-preserving near-action of a L\'evy group on a standard probability space is whirly.
\end{theorem}

We now turn to Wu's quantitative strengthening of whirliness, formulated first for general near-actions and then specialized to single transformations.

\begin{definition}[Uniform hitting capacity and uniform whirliness]\label{def:uniformly-whirly}
Let a Polish group $G$ have a probability-preserving near-action on a standard atomless probability space $(X,\mu)$. For an identity neighborhood $U\subseteq G$ and numbers $\alpha,\beta\in(0,1)$, the \emph{uniform hitting capacity} of $U$ at masses $(\alpha,\beta)$ is
\[
\kappa_U^X(\alpha,\beta)
=\inf_{\substack{\mu(A)=\alpha\\ \mu(B)=\beta}}\;\sup_{g\in U}\mu(A\cap gB),
\]
where the infimum runs over all measurable sets $A,B\subseteq X$ with $\mu(A)=\alpha$ and $\mu(B)=\beta$ (a nonempty family since $\mu$ is atomless). The near-action is \emph{uniformly whirly} if $\kappa_U^X(\alpha,\beta)>0$ for every identity neighborhood $U\subseteq G$ and all $\alpha,\beta\in(0,1)$.
\end{definition}

Every uniformly whirly near-action on a standard atomless probability space is whirly: any sets $A,B$ of positive measure contain subsets $A'\subseteq A$, $B'\subseteq B$ of positive masses $\alpha,\beta\in(0,1)$, and $\kappa_U^X(\alpha,\beta)>0$ produces $g\in U$ with $\mu(A\cap gB)\ge\mu(A'\cap gB')>0$. Notice also that because every identity neighborhood contains a symmetric identity neighborhood $U_0=U_0^{-1}$ and $\mu(A\cap gB)=\mu(g^{-1}A\cap B)$, replacing $\mu(A\cap gB)$ with $\mu(gA\cap B)$ defines the exact same property.

In the setting of a single measure-preserving transformation $T\in\Aut(X,\mu)$ of a standard atomless probability space, the \emph{cyclic closure} of $T$ is the closed abelian subgroup
\[
\Lambda(T)=\overline{\{T^n:n\in\Z\}}\le\Aut(X,\mu),
\]
endowed with the topology induced from the weak topology on $\Aut(X,\mu)$, and its \emph{natural near-action} is the inclusion $\Lambda(T)\hookrightarrow\Aut(X,\mu)$. A topological group is \emph{monothetic} if it contains a dense cyclic subgroup, and a generator of such a subgroup is a \emph{topological generator}.

\begin{definition}[Rigid, whirly, and uniformly whirly transformations~\cite{Wu2017}]\label{def:wu}
Let $(X,\mu)$ be a standard atomless probability space and $T\in\Aut(X,\mu)$.
\begin{enumerate}[label=(\roman*)]
\item $T$ is \emph{rigid} if there exists a sequence of integers $n_j\to\infty$ such that $T^{n_j}\to\Id$ in the weak topology of $\Aut(X,\mu)$.
\item A rigid transformation $T$ is \emph{whirly} if for every weak identity neighborhood $U\subseteq\Aut(X,\mu)$ and all measurable sets $A,B\subseteq X$ of positive measure, there exists $n\in\Z$ with $T^n\in U$ and $\mu(T^nA\cap B)>0$.
\item A rigid transformation $T$ is \emph{uniformly whirly} if for every weak identity neighborhood $U\subseteq\Aut(X,\mu)$ and all $\alpha,\beta\in(0,1)$,
\[
\inf_{\substack{\mu(A)=\alpha\\ \mu(B)=\beta}}\;\sup_{n\in\Z:\,T^n\in U}\mu(T^nA\cap B)>0.
\]
\end{enumerate}
\end{definition}

The following lemma bridges Definition~\ref{def:wu} and the group-action notions in Definitions~\ref{def:whirly} and~\ref{def:uniformly-whirly}; we will use it at the end of Section~\ref{sec:not-uniform} to transfer properties of a monothetic L\'evy group directly to a single rigid transformation.

\begin{lemma}[Monothetic reduction for rigid transformations]\label{lem:monothetic-bridge}
Let $(X,\mu)$ be a standard atomless probability space and let $T\in\Aut(X,\mu)$ be rigid.
\begin{enumerate}[label=(\roman*)]
\item The positive powers $\{T^n:n\ge 1\}$ are dense in $\Lambda(T)$.
\item For every open identity neighborhood $U\subseteq\Aut(X,\mu)$ and all measurable sets $A,B\subseteq X$,
\[
\sup_{g\in\Lambda(T)\cap U}\mu(gA\cap B)
=\sup_{n\in\Z:\,T^n\in U}\mu(T^nA\cap B)
=\sup_{n\ge 1:\,T^n\in U}\mu(T^nA\cap B).
\]
\item Consequently, $T$ is whirly (respectively, uniformly whirly) in the sense of Definition~\ref{def:wu} if and only if the natural near-action of $\Lambda(T)$ on $(X,\mu)$ is whirly (respectively, uniformly whirly).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Choose integers $n_j\to\infty$ with $T^{n_j}\to\Id$. For any $k\in\Z$, we have $n_j+k\ge 1$ for all sufficiently large $j$, and $T^{n_j+k}=T^{n_j}T^k\to T^k$. Thus every power $T^k$ ($k\in\Z$) lies in $\overline{\{T^n:n\ge 1\}}$, so $\overline{\{T^n:n\ge 1\}}=\Lambda(T)$.

(ii) Since $U$ is open and $\{T^n:n\ge 1\}$ is dense in $\Lambda(T)$, the set $\{T^n:n\ge 1\}\cap U$ is dense in $\Lambda(T)\cap U$. Because the map $g\mapsto\mu(gA\cap B)$ is continuous on $\Aut(X,\mu)$ (as $|\mu(gA\cap B)-\mu(hA\cap B)|\le\mu(gA\symdiff hA)$), its supremum over $\Lambda(T)\cap U$ equals its supremum over any dense subset, yielding both equalities.

(iii) Every identity neighborhood of $\Lambda(T)$ has the form $\Lambda(T)\cap U$ for an identity neighborhood $U$ of $\Aut(X,\mu)$ and contains $\Lambda(T)\cap U_0$ for a symmetric open identity neighborhood $U_0\subseteq U$. By monotonicity of the suprema in the neighborhood, it suffices to verify whirliness and uniform whirliness on symmetric open identity neighborhoods $U_0$, where $\sup_{g\in\Lambda(T)\cap U_0}\mu(A\cap gB)=\sup_{g\in\Lambda(T)\cap U_0}\mu(gA\cap B)$ by symmetry of $U_0$. Applying~(ii) to $U_0$ yields both equivalences.
\end{proof}

\section{Maximal spatial factors of independent products}\label{sec:products}

In this section we prove Theorem~\ref{thm:product-main}, deduce Corollary~\ref{cor:whirly-products}, and demonstrate with Proposition~\ref{prop:relative-failure} that independence cannot be relaxed to conditional independence over a nonatomic spatial factor.

The key mechanism in Theorem~\ref{thm:product-main} is that partial integration against any integrable weight on one factor maps norm-continuous functions on a product into norm-continuous functions on the complementary factor. The proof relies only on measure preservation and strong $L^1$-continuity of the Koopman representation.

\begin{lemma}[Partial integration preserves norm-continuity]\label{lem:slicing}
Let $G$ be a topological group with probability-preserving near-actions on standard probability spaces $(X,\mu)$ and $(Y,\nu)$. Write $U_g$, $V_g$, and $W_g$ for the Koopman operators on $X$, $Y$, and the independent product $(X\times Y,\mu\otimes\nu)$ with the diagonal action (whose construction and continuity as a near-action are verified independently for all finite or countable products in Step~1 of the proof of Theorem~\ref{thm:product-main}). For $F\in L^\infty(X\times Y,\mu\otimes\nu)$ and $h\in L^1(Y,\nu)$, define the slice $S_hF\in L^\infty(X,\mu)$ by
\[
(S_hF)(x)=\int_Y F(x,y)h(y)\,d\nu(y).
\]
Then $\|S_hF\|_\infty\le\|F\|_\infty\|h\|_1$, the equivariance identity $U_g(S_hF)=S_{V_gh}(W_gF)$ holds for all $g\in G$, and
\begin{equation}\label{eq:slice-continuity}
\|U_g(S_hF)-S_hF\|_\infty
\le \|W_gF-F\|_\infty\|h\|_1 + \|F\|_\infty\|V_gh-h\|_1.
\end{equation}
In particular, if $F\in\cC_G(X\times Y)$, then $S_hF\in\cC_G(X)$ for every $h\in L^1(Y,\nu)$.
\end{lemma}

\begin{proof}
By Fubini's theorem, $S_hF$ is well-defined modulo $\mu$-null sets and satisfies $|(S_hF)(x)|\le\|F\|_\infty\int_Y|h(y)|\,d\nu(y)$ for $\mu$-almost every $x\in X$, giving $\|S_hF\|_\infty\le\|F\|_\infty\|h\|_1$.

Fix $g\in G$. Because $(X,\mu)$ and $(Y,\nu)$ are standard probability spaces, the measure-algebra automorphisms corresponding to $g$ are represented by measure-preserving Borel automorphisms of $X$ and $Y$. Using the measure-preserving substitution $y\mapsto g^{-1}y$ on $(Y,\nu)$, we obtain for $\mu$-almost every $x\in X$
\begin{align*}
\bigl(U_g(S_hF)\bigr)(x)
&=\int_Y F(g^{-1}x,y)h(y)\,d\nu(y)\\
&=\int_Y F(g^{-1}x,g^{-1}y)h(g^{-1}y)\,d\nu(y)
=\bigl(S_{V_gh}(W_gF)\bigr)(x).
\end{align*}
Thus $U_g(S_hF)=S_{V_gh}(W_gF)$. Writing
\[
U_g(S_hF)-S_hF
=S_{V_gh}(W_gF-F)+S_{V_gh-h}F
\]
and applying the $L^\infty$-bound together with $\|V_gh\|_1=\|h\|_1$ gives~\eqref{eq:slice-continuity}.

Finally, if $F\in\cC_G(X\times Y)$, then $\|W_gF-F\|_\infty\to 0$ as $g\to e$, while $\|V_gh-h\|_1\to 0$ as $g\to e$ by strong $L^1$-continuity of the Koopman representation $V$. Hence $\|U_g(S_hF)-S_hF\|_\infty\to 0$ as $g\to e$, so $S_hF\in\cC_G(X)$.
\end{proof}

We now apply Lemma~\ref{lem:slicing} to each coordinate of a finite or countable independent product.

\begin{proof}[Proof of Theorem~\ref{thm:product-main}]
Write $U^{(i)}_g$ for the Koopman operator of $g\in G$ on $(X_i,\mu_i)$ and $W_g$ for the diagonal Koopman operator on $(X,\mu)=\prod_{i\in I}(X_i,\mu_i)$. Because $I$ is finite or countable, $(X,\mu)$ is a standard probability space.

\medskip
\noindent\emph{Step 1: Construction and continuity of the diagonal near-action.}
For each $g\in G$ and $i\in I$, choose a Borel automorphism $T^{(i)}_g$ of $(X_i,\mu_i)$ representing the action of $g$ on $(X_i,\mu_i)$, and let $T_g$ be the product Borel automorphism $(x_i)_{i\in I}\mapsto(T^{(i)}_g x_i)_{i\in I}$ of $(X,\mu)$, which preserves $\mu=\bigotimes_{i\in I}\mu_i$. Because $I$ is finite or countable, changing any representative $T^{(i)}_g$ on a $\mu_i$-null set alters $T_g$ only on a countable union of $\mu$-null coordinate cylinders, so the class of $T_g$ in $\Aut(X,\mu)$ is well-defined; for the same reason, for each fixed $g,h\in G$ we have $T_{gh}=T_gT_h$ modulo $\mu$-null sets, defining a group homomorphism $G\to\Aut(X,\mu)$ with Koopman operators $W_g$. For any finite subset $J\subseteq I$ and bounded functions $f_i\in L^\infty(X_i,\mu_i)$ ($i\in J$), consider the elementary tensor $\varphi=\bigotimes_{i\in J}f_i\in L^2(X,\mu)$ (understood with factor $1$ in coordinates outside $J$). Writing $W_g\varphi-\varphi$ as a telescoping sum over $i\in J$ and using unitarity of $U^{(i)}_g$ yields
\[
\|W_g\varphi-\varphi\|_2
\le\sum_{i\in J}\Bigl(\prod_{j\in J\setminus\{i\}}\|f_j\|_\infty\Bigr)\|U^{(i)}_gf_i-f_i\|_2
\longrightarrow 0
\qquad(g\to e).
\]
Since finite linear combinations of such bounded elementary tensors are dense in $L^2(X,\mu)$ and the operators $W_g$ are unitary, it follows that $g\mapsto W_g$ is strongly continuous on $L^2(X,\mu)$, so $G\to\Aut(X,\mu)$ is a continuous near-action.

\medskip
\noindent\emph{Step 2: Coordinatewise containment.}
If $|I|=1$, there is nothing to prove, so assume $|I|\ge 2$. For each $i\in I$, let $P_i=\E(\cdot\mid\cD_{X_i})$ be the orthogonal projection of $L^2(X_i,\mu_i)$ onto $L^2(X_i,\cD_{X_i},\mu_i)$. Factor $(X,\mu)$ as $(X_i,\mu_i)\times(X_{\neq i},\mu_{\neq i})$, where $X_{\neq i}=\prod_{j\in I\setminus\{i\}}X_j$ carries the product measure $\mu_{\neq i}=\bigotimes_{j\neq i}\mu_j$ and the diagonal near-action (continuous by Step~1). Let $\widetilde{P}_i$ be the orthogonal projection on $L^2(X,\mu)$ acting as $P_i$ in coordinate $i$ and as the identity in all other coordinates, that is, the conditional expectation onto $\cD_{X_i}\otimes\bigotimes_{j\neq i}\mathcal{B}_{X_j}$ (where $\mathcal{B}_{X_j}$ is the Borel $\sigma$-algebra of $X_j$).

Let $F\in\cC_G(X)$. By Lemma~\ref{lem:slicing} applied to $X_i\times X_{\neq i}$, for every $h\in L^2(X_{\neq i},\mu_{\neq i})\subseteq L^1(X_{\neq i},\mu_{\neq i})$ the slice $S_hF$ belongs to $\cC_G(X_i)$, and hence to $L^2(X_i,\cD_{X_i},\mu_i)$. Therefore, for every $u\in L^2(X_i,\cD_{X_i},\mu_i)^\perp$ and every $h\in L^2(X_{\neq i},\mu_{\neq i})$, Fubini's theorem gives
\[
\langle F,\,u\otimes\bar{h}\rangle_{L^2(X)}
=\int_{X_i}\Bigl(\int_{X_{\neq i}}F(x_i,y)h(y)\,d\mu_{\neq i}(y)\Bigr)\overline{u(x_i)}\,d\mu_i(x_i)
=\langle S_hF,\,u\rangle_{L^2(X_i)}=0.
\]
For any $f\in L^2(X_i,\mu_i)$ and $h\in L^2(X_{\neq i},\mu_{\neq i})$, we have $(\Id-\widetilde{P}_i)(f\otimes\bar{h})=((\Id-P_i)f)\otimes\bar{h}$, where $(\Id-P_i)f$ lies in $L^2(X_i,\cD_{X_i},\mu_i)^\perp$. Because the span of the tensors $f\otimes\bar{h}$ is dense in $L^2(X,\mu)$ and $\Id-\widetilde{P}_i$ is a bounded orthogonal projection, the range $(\Id-\widetilde{P}_i)L^2(X,\mu)$ is the closed linear span of all tensors $u\otimes\bar{h}$ with $u\in L^2(X_i,\cD_{X_i},\mu_i)^\perp$ and $h\in L^2(X_{\neq i},\mu_{\neq i})$. Consequently $F\perp(\Id-\widetilde{P}_i)L^2(X,\mu)$, meaning that
\begin{equation}\label{eq:fixed-by-Pi}
\widetilde{P}_i F = F
\qquad\text{for every }i\in I.
\end{equation}

\medskip
\noindent\emph{Step 3: Upper inclusion $\cD_X\subseteq\bigotimes_{i\in I}\cD_{X_i}$.}
Choose an increasing sequence of finite subsets $J_1\subseteq J_2\subseteq\cdots\subseteq I$ with $\bigcup_{n=1}^\infty J_n=I$ (if $I$ is finite, take $J_n=I$ for all $n$), and set $Q_n=\prod_{i\in J_n}\widetilde{P}_i$. On any finite-coordinate tensor $\varphi=\bigotimes_{j\in A}\varphi_j$ (with $A\subseteq I$ finite and $\varphi_j\in L^2(X_j,\mu_j)$), the projections $\widetilde{P}_i$ act independently in each coordinate, so they commute and for every $n$ with $J_n\supseteq A$ we have
\[
Q_n\varphi = \bigotimes_{j\in A}(P_j\varphi_j).
\]
Let $Q=\E\bigl(\cdot\mid\bigotimes_{i\in I}\cD_{X_i}\bigr)$ be the orthogonal projection of $L^2(X,\mu)$ onto $L^2\bigl(X,\bigotimes_{i\in I}\cD_{X_i},\mu\bigr)$. We claim that $Q\varphi=\bigotimes_{j\in A}(P_j\varphi_j)$ as well. Indeed, $\bigotimes_{j\in A}(P_j\varphi_j)$ is $\bigotimes_{i\in I}\cD_{X_i}$-measurable, and for any finite-coordinate rectangle $R=\bigcap_{j\in B}\pi_j^{-1}(D_j)$ with $B\subseteq I$ finite and $D_j\in\cD_{X_j}$ (where $\pi_j:X\to X_j$ is the coordinate projection), independence of the coordinates gives
\[
\int_R \Bigl(\bigotimes_{j\in A}\varphi_j\Bigr)\,d\mu
=\prod_{j\in A\cup B}\int_{X_j}\tilde{\varphi}_j\tilde{\one}_j\,d\mu_j
=\prod_{j\in A\cup B}\int_{X_j}(P_j\tilde{\varphi}_j)\tilde{\one}_j\,d\mu_j
=\int_R\Bigl(\bigotimes_{j\in A}P_j\varphi_j\Bigr)\,d\mu,
\]
where $\tilde{\varphi}_j=\varphi_j$ for $j\in A$ and $1$ otherwise, and $\tilde{\one}_j=\one_{D_j}$ for $j\in B$ and $1$ otherwise (using $P_j 1=1$). Since such rectangles form a $\pi$-system generating $\bigotimes_{i\in I}\cD_{X_i}$, the two integrals agree on every set in $\bigotimes_{i\in I}\cD_{X_i}$ by Dynkin's $\pi$-$\lambda$ theorem, confirming $Q\varphi=\bigotimes_{j\in A}(P_j\varphi_j)=Q_n\varphi$ for all $n$ with $J_n\supseteq A$.

Because $\|Q_n\|\le 1$ and finite-coordinate tensors span a dense subspace of $L^2(X,\mu)$, it follows that $Q_n\to Q$ strongly on $L^2(X,\mu)$. For any $F\in\cC_G(X)$, equation~\eqref{eq:fixed-by-Pi} gives $Q_nF=F$ for every $n$, and passing to the limit $n\to\infty$ yields $QF=F$. Thus every $F\in\cC_G(X)$ is $\bigotimes_{i\in I}\cD_{X_i}$-measurable modulo $\mu$-null sets, so $\cD_X\subseteq\bigotimes_{i\in I}\cD_{X_i}$.

\medskip
\noindent\emph{Step 4: Lower inclusion $\bigotimes_{i\in I}\cD_{X_i}\subseteq\cD_X$ and spatial conclusion.}
For any $i\in I$ and $f\in\cC_G(X_i)$, the pullback $f\circ\pi_i\in L^\infty(X,\mu)$ satisfies
\[
\|W_g(f\circ\pi_i)-f\circ\pi_i\|_\infty
=\|U^{(i)}_gf-f\|_\infty\longrightarrow 0
\qquad(g\to e),
\]
so $f\circ\pi_i\in\cC_G(X)$. As these pullbacks generate $\bigotimes_{i\in I}\cD_{X_i}$, we obtain $\bigotimes_{i\in I}\cD_{X_i}\subseteq\cD_X$, completing the proof that $\cD_X=\bigotimes_{i\in I}\cD_{X_i}$ modulo $\mu$-null sets.

Finally, when $G$ is a Polish group, Theorem~\ref{thm:gw}(i) identifies $\cD_{X_i}$ with the maximal spatial factor of $(X_i,\mu_i)$ and $\cD_X$ with the maximal spatial factor of $(X,\mu)$, yielding the final assertion.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:whirly-products}]
By Theorem~\ref{thm:gw}(ii), each factor $(X_i,\mu_i)$ is whirly if and only if $\cD_{X_i}$ is trivial modulo $\mu_i$-null sets. By Theorem~\ref{thm:product-main}, $\cD_X=\bigotimes_{i\in I}\cD_{X_i}$ is therefore trivial modulo $\mu$-null sets, so $(X,\mu)$ is whirly by Theorem~\ref{thm:gw}(ii).
\end{proof}

We close this section by showing that independence in Theorem~\ref{thm:product-main} cannot be replaced by conditional independence over a common spatial factor. Recall that if a near-action of $G$ on $(X,\mu)$ factors onto a spatial factor $(Z,\lambda)$ with disintegration $\mu=\int_Z\mu_z\,d\lambda(z)$ (so $g_*\mu_z=\mu_{gz}$ for $\lambda$-almost every $z\in Z$ and each $g\in G$), the \emph{relatively independent square} $X\times_Z X$ is obtained by equipping the fibered square with the measure $\int_Z(\mu_z\otimes\mu_z)\,d\lambda(z)$ and the diagonal $G$-action.

\begin{proposition}[Failure for relatively independent products]\label{prop:relative-failure}
Let $Z=[0,1)$ with Lebesgue measure $m$, let $K=\{-1,1\}$ with the uniform probability measure, and let $G=L^0(Z,K)$ be the group of measurable maps $Z\to K$ modulo null sets under pointwise multiplication, equipped with the complete invariant metric $d(g,h)=m(\{z\in Z:g(z)\neq h(z)\})$. Consider the continuous probability-preserving near-action of the Polish group $G$ on $X=Z\times K$ (with product measure) given by
\[
g\cdot(z,t)=\bigl(z,\,g(z)t\bigr).
\]
Then the maximal spatial factor of $X$ is the base $Z$, that is, $\cD_X=\sigma(z)$, whereas the relatively independent square $X\times_Z X=Z\times K^2$ with diagonal action $g\cdot(z,t_1,t_2)=\bigl(z,\,g(z)t_1,\,g(z)t_2\bigr)$ has
\[
\cD_{X\times_Z X}=\sigma(z,t_1t_2)\supsetneq\sigma(z).
\]
\end{proposition}

\begin{proof}
It is standard that $(G,d)$ is a Polish abelian group: if $(g_k)$ is $d$-Cauchy, a subsequence $(g_{k_j})$ with $\sum_j d(g_{k_{j+1}},g_{k_j})<\infty$ stabilizes almost everywhere by the Borel--Cantelli lemma and gives the $d$-limit; finite step functions with rational endpoints form a countable dense subset. For any measurable set $A\subseteq X$, we have $gA\symdiff hA\subseteq\{g\neq h\}\times K$, so $\mu(gA\symdiff hA)\le d(g,h)$; thus the action on $X$ (and by the same estimate on $X\times_Z X$) is a continuous near-action.

Every bounded measurable function of $z$ alone is $G$-invariant, hence lies in $\cC_G(X)$, so $\sigma(z)\subseteq\cD_X$. Conversely, let $F\in\cC_G(X)$ and $\varepsilon>0$. Choose $\delta>0$ such that $d(g,1)<\delta$ implies $\|U_gF-F\|_\infty<\varepsilon$. Partition $Z$ into finitely many measurable subsets $Z_1,\dots,Z_r$ with $m(Z_j)<\delta$, and define $g_j\in G$ to equal $-1$ on $Z_j$ and $1$ off $Z_j$. Then $d(g_j,1)=m(Z_j)<\delta$, while on $Z_j\times K$ the automorphism $g_j$ acts as the fiber flip $(z,t)\mapsto(z,-t)$. Hence $|F(z,-t)-F(z,t)|\le\varepsilon$ for almost every $(z,t)\in Z_j\times K$. Taking the union over $j=1,\dots,r$ gives $\|F(z,-t)-F(z,t)\|_\infty\le\varepsilon$, and letting $\varepsilon\to 0$ shows that $F(z,t)=F(z,-t)$ almost everywhere, so $F$ is $\sigma(z)$-measurable. Thus $\cD_X=\sigma(z)$.

On $X\times_Z X=Z\times K^2$, the function $(z,t_1,t_2)\mapsto t_1t_2$ is $G$-invariant because $g(z)t_1\cdot g(z)t_2=g(z)^2t_1t_2=t_1t_2$. Hence $\sigma(z,t_1t_2)\subseteq\cD_{X\times_Z X}$. Applying the exact same partition argument with the elements $g_j$ shows that every $F\in\cC_G(X\times_Z X)$ is almost everywhere invariant under the simultaneous flip $(z,t_1,t_2)\mapsto(z,-t_1,-t_2)$, so $F$ is a function of $(z,t_1t_2)$ alone. Thus $\cD_{X\times_Z X}=\sigma(z,t_1t_2)$, which strictly contains $\sigma(z)$ because $t_1t_2$ is a uniform sign independent of $z$. By Theorem~\ref{thm:gw}(i), these $\sigma$-algebras give the respective maximal spatial factors.
\end{proof}

\section{A rigid whirly transformation that is not uniformly whirly}\label{sec:not-uniform}

In this section we prove Theorem~\ref{thm:not-uniform}, answering Wu's question whether whirliness implies uniform whirliness. We first collect four auxiliary results:
\begin{enumerate}[label=(\arabic*)]
\item a coordinate variance and concentration inequality on product spaces (Lemma~\ref{lem:efron-stein}), used to prove that our dyadic-energy group $G_w$ is a L\'evy group;
\item a general lemma showing that L\'evy groups have no nontrivial continuous finite-dimensional unitary representations (Lemma~\ref{lem:levy-no-fd}), used to verify weak mixing of our Gaussian near-action;
\item the Gaussian realization functor for orthogonal representations (Lemma~\ref{lem:gaussian-realization}), used to embed $G_w$ as a closed subgroup of $\Aut(\Omega,\gamma)$;
\item a quantitative Gaussian half-set estimate for finite-rank projections (Lemma~\ref{lem:half-set}), used to construct uniformly almost-invariant half-sets on balls of $G_w$.
\end{enumerate}

\subsection*{Probabilistic and representation-theoretic tools}

We begin with the classical Efron--Stein variance inequality~\cite{EfronStein1981,Steele1986} together with a zero-mass tail bound, which will establish measure concentration on the approximating dyadic tori $\T^{2^n}$.

\begin{lemma}[Coordinate variance and tail bound]\label{lem:efron-stein}
Let $Y_1,\dots,Y_n$ be independent random variables and let $f=f(Y_1,\dots,Y_n)$ be a real square-integrable function.
\begin{enumerate}[label=(\roman*)]
\item Let $\Var_j(f)$ denote the variance of $f$ with respect to $Y_j$ with all other variables held fixed. Then
\[
\Var(f)\le\sum_{j=1}^n\E[\Var_j(f)].
\]
In particular, if changing $Y_j$ alone alters the value of $f$ by at most $c_j$, then $\Var(f)\le\frac14\sum_{j=1}^n c_j^2$.
\item If in addition $f\ge 0$ and $\Prob(f=0)\ge b>0$, then for every $r>0$,
\[
\Prob(f\ge r)\le\frac{\Var(f)}{br^2}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We induct on $n$, the case $n=1$ being an equality. For $n\ge 2$, let $g(Y_1,\dots,Y_{n-1})=\E[f\mid Y_1,\dots,Y_{n-1}]$. By the law of total variance,
\[
\Var(f)=\E[\Var_n(f)]+\Var(g).
\]
By the induction hypothesis, $\Var(g)\le\sum_{j=1}^{n-1}\E[\Var_j(g)]$. For each $j<n$, fix all coordinates except $Y_j$ and $Y_n$, and write $Z(Y_j,Y_n)$ for the resulting function of the two independent variables $(Y_j,Y_n)$ and $m(Y_n)=\E_{Y_j}[Z(Y_j,Y_n)]$. By Jensen's inequality for $u\mapsto u^2$ and independence of $Y_j$ and $Y_n$,
\[
\Var_{Y_j}\bigl(\E_{Y_n}[Z]\bigr)
=\E_{Y_j}\Bigl[\bigl(\E_{Y_n}[Z-m(Y_n)]\bigr)^2\Bigr]
\le\E_{Y_j}\E_{Y_n}\bigl[(Z-m(Y_n))^2\bigr]
=\E_{Y_n}\bigl[\Var_{Y_j}(Z)\bigr].
\]
Taking expectations over the remaining coordinates gives $\E[\Var_j(g)]\le\E[\Var_j(f)]$, completing the induction. If changing $Y_j$ alone varies $f$ within an interval $[a,a+c_j]$ of length $c_j$, then $\Var_j(f)\le\E_j[(f-(a+c_j/2))^2]\le c_j^2/4$, yielding $\Var(f)\le\frac14\sum_{j=1}^n c_j^2$.

(ii) Since $f\ge 0$ and $\Prob(f>0)\le 1-b$, the Cauchy--Schwarz inequality gives
\[
(\E[f])^2=\bigl(\E[f\one_{\{f>0\}}]\bigr)^2\le\Prob(f>0)\,\E[f^2]\le(1-b)\,\E[f^2],
\]
whence $\Var(f)=\E[f^2]-(\E[f])^2\ge b\,\E[f^2]$. Markov's inequality now gives $\Prob(f\ge r)\le\E[f^2]/r^2\le\Var(f)/(br^2)$.
\end{proof}

Next we record a general structural property of L\'evy groups: they have no nontrivial continuous finite-dimensional unitary representations. This is an immediate consequence of Gromov and Milman's theorem~\cite{GromovMilman1983} that every L\'evy group is extremely amenable (a nontrivial continuous homomorphism $\pi:G\to\Unit(d)$ would give a fixed-point-free action on the compact group $\overline{\pi(G)}$), and also admits a direct proof from Definition~\ref{def:levy}.

\begin{lemma}[No nontrivial continuous finite-dimensional unitary representations]\label{lem:levy-no-fd}
Let $G$ be a L\'evy group. Every continuous homomorphism $\pi:G\to\Unit(d)$ ($d\ge 1$) is trivial. Consequently, if $\rho:G\to\Orth(E)$ is a strongly continuous orthogonal representation of $G$ on a real Hilbert space $E$ with no nonzero invariant vectors, then $\rho$ has no nonzero finite-dimensional invariant subspace.
\end{lemma}

\begin{proof}
Let $d_G$ be a compatible right-invariant metric on $G$ and $(K_n,d_G|_{K_n},h_n)$ a L\'evy family of increasing compact subgroups with dense union. Suppose for contradiction that $\pi:G\to\Unit(d)$ is continuous and nontrivial, and equip the compact group $L=\overline{\pi(G)}\le\Unit(d)$ with the compatible bi-invariant operator-norm metric $d_L(u,v)=\|u-v\|_{\mathrm{op}}$. By density of $\bigcup_n K_n$, there exist $n_0$ and $g_0\in K_{n_0}$ with $c\coloneqq d_L(\pi(g_0),I)>0$. Because $d_G$ and $d_L$ are right-invariant and $\pi$ is a continuous homomorphism, $\pi$ is uniformly continuous: there is $\varepsilon>0$ such that $d_G(x,y)<\varepsilon$ implies $d_L(\pi(x),\pi(y))<c/3$.

Cover the compact space $L$ by finitely many open balls $W_1,\dots,W_r$ of $d_L$-diameter at most $c/3$. For each $n\ge n_0$, choose $j_n$ so that $A_n\coloneqq\pi^{-1}(W_{j_n})\cap K_n$ has Haar measure $h_n(A_n)\ge 1/r$. Since $g_0\in K_n$, the translate $g_0A_n\subseteq K_n$ also has $h_n(g_0A_n)=h_n(A_n)\ge 1/r$. For any $x\in A_n$ and $y\in g_0A_n$, we have $\pi(y)\in\pi(g_0)W_{j_n}$, so $d_L(\pi(y),\pi(g_0)\pi(x))\le c/3$, and hence
\[
d_L(\pi(y),\pi(x))
\ge d_L(\pi(g_0)\pi(x),\pi(x))-\frac{c}{3}
=c-\frac{c}{3}=\frac{2c}{3}>\frac{c}{3}.
\]
Thus $d_G(y,x)\ge\varepsilon$, showing that $B_{d_G}(A_n,\varepsilon)$ is disjoint from $g_0A_n$. Therefore $h_n(B_{d_G}(A_n,\varepsilon))\le 1-1/r$ for all $n\ge n_0$, contradicting that $(K_n,d_G|_{K_n},h_n)$ is a L\'evy family.

For the second assertion, if $V\subseteq E$ is a finite-dimensional $\rho(G)$-invariant subspace, then complexifying $\rho|_V$ yields a continuous homomorphism $G\to\Unit(V_\C)$, which is trivial by the first part. Hence every vector in $V$ is $\rho(G)$-invariant, so $V=\{0\}$.
\end{proof}

We now recall the standard Gaussian realization of orthogonal representations (see~\cite[Chapter~14]{CornfeldFominSinai1982}, \cite{Kechris2010}, \cite[Section~6]{Pestov2010}, and also~\cite{HollSchneider2026}, where related Gaussian embeddings and weak-mixing results are used to construct non-amenable whirly groups), summarizing the exact properties we need. Recall that a probability-preserving near-action of $G$ on $(X,\mu)$ is \emph{weakly mixing} if its Koopman representation on the zero-mean subspace $L^2_0(X,\mu)=\{f\in L^2(X,\mu):\int_X f\,d\mu=0\}$ has no nonzero finite-dimensional invariant subspace; in particular, it has no nonzero invariant vector in $L^2_0(X,\mu)$ and is therefore ergodic. For a Hilbert--Schmidt operator $T$ between Hilbert spaces, we write $\|T\|_\HS=\bigl(\Tr(T^*T)\bigr)^{1/2}$ for its Hilbert--Schmidt norm.

\begin{lemma}[Gaussian realization of orthogonal representations]\label{lem:gaussian-realization}
Let $E$ be a separable real Hilbert space, and endow its orthogonal group $\Orth(E)$ with the strong operator topology. There exist a standard probability space $(\Omega_E,\gamma_E)$, a real-linear isometry $W:E\to L^2(\Omega_E,\gamma_E;\R)$ onto a closed subspace of centered jointly Gaussian random variables generating the Borel $\sigma$-algebra of $\Omega_E$ modulo null sets, and a topological group embedding
\[
\Gamma:\Orth(E)\longrightarrow\Aut(\Omega_E,\gamma_E)
\]
with closed image, satisfying the intertwining relation
\begin{equation}\label{eq:gaussian-intertwine}
W(v)\circ\Gamma(u)^{-1}=W(uv)
\qquad\text{for all }v\in E,\ u\in\Orth(E).
\end{equation}
Moreover:
\begin{enumerate}[label=(\roman*)]
\item If $E\neq\{0\}$, then $\gamma_E$ is atomless.
\item For an orthogonal direct sum $E=E_1\oplus E_2$, the realizations can be chosen so that $(\Omega_E,\gamma_E)=(\Omega_{E_1}\times\Omega_{E_2},\gamma_{E_1}\otimes\gamma_{E_2})$ and $\Gamma(u_1\oplus u_2)=\Gamma(u_1)\times\Gamma(u_2)$ for all $u_i\in\Orth(E_i)$.
\item If $G$ is a topological group and $\rho:G\to\Orth(E)$ is a strongly continuous orthogonal representation with no nonzero finite-dimensional invariant subspace, then the Gaussian near-action $\Gamma\circ\rho:G\to\Aut(\Omega_E,\gamma_E)$ is weakly mixing, and in particular ergodic.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose an orthonormal basis $(e_k)$ of $E$ and let $(\Omega_E,\gamma_E)=(\R^{\dim E},\gamma_1^{\otimes\dim E})$, where $\gamma_1$ is the standard normal distribution $\mathcal{N}(0,1)$ on $\R$ (if $E=\{0\}$, $\Omega_E$ is a singleton). Mapping $e_k$ to the $k$-th coordinate functional extends uniquely to a real-linear isometry $W:E\to L^2(\Omega_E,\gamma_E;\R)$ whose image consists of centered jointly Gaussian variables generating the measure algebra of $\Omega_E$. For $u\in\Orth(E)$, choosing Borel representatives of $W(ue_k)$ defines a Borel map $\Psi_u:\Omega_E\to\Omega_E$, $\Psi_u(\omega)=(W(ue_k)(\omega))_k$. Because $(W(ue_k))$ has the same covariance matrix as $(W(e_k))$ and hence the same joint Gaussian law, $\Psi_u$ preserves $\gamma_E$, so composition $f\mapsto f\circ\Psi_u$ is an $L^2$-isometry satisfying $W(e_k)\circ\Psi_u=W(ue_k)$ and therefore $W(v)\circ\Psi_u=W(uv)$ for all $v\in E$ by linearity and $L^2$-continuity. Consequently, for all $u_1,u_2\in\Orth(E)$ and every $k$, we have $W(e_k)\circ(\Psi_{u_2}\circ\Psi_{u_1})=W(u_2e_k)\circ\Psi_{u_1}=W(u_1u_2e_k)=W(e_k)\circ\Psi_{u_1u_2}$ almost everywhere, so $\Psi_{u_2}\circ\Psi_{u_1}=\Psi_{u_1u_2}$ modulo null sets (as the coordinate functionals separate points of $\Omega_E$). In particular, $\Psi_u\circ\Psi_{u^{-1}}=\Psi_{u^{-1}}\circ\Psi_u=\Id$ modulo null sets. Setting $B_0=\{\omega\in\Omega_E:\Psi_u(\Psi_{u^{-1}}(\omega))=\omega=\Psi_{u^{-1}}(\Psi_u(\omega))\}$, $B_{n+1}=B_n\cap\Psi_u^{-1}(B_n)\cap\Psi_{u^{-1}}^{-1}(B_n)$, and $\Omega_0=\bigcap_{n=0}^\infty B_n$ gives a conull Borel set $\Omega_0$ invariant under $\Psi_u$ and $\Psi_{u^{-1}}$ on which they are mutual Borel inverses; extending $\Psi_{u^{-1}}|_{\Omega_0}$ by the identity off $\Omega_0$ defines $\Gamma(u)\in\Aut(\Omega_E,\gamma_E)$, the unique automorphism satisfying~\eqref{eq:gaussian-intertwine}, and $u\mapsto\Gamma(u)$ is an injective group homomorphism.

By the Wiener chaos decomposition, $L^2(\Omega_E,\gamma_E)$ splits as the orthogonal direct sum $\bigoplus_{n=0}^\infty \cH_n$, where $\cH_0=\C$ and $\cH_n$ is unitarily equivalent to the $n$-th symmetric Hilbert tensor power of $E_\C$, on which the Koopman operator $U_{\Gamma(u)}$ acts as $u_\C^{\otimes n}$. Strong convergence $u_j\to u$ in $\Orth(E)$ therefore implies strong convergence $U_{\Gamma(u_j)}\to U_{\Gamma(u)}$ on every $\cH_n$ and hence on $L^2(\Omega_E,\gamma_E)$; conversely, restricting $U_{\Gamma(u_j)}\to U_{\Gamma(u)}$ to $W(E)$ recovers $u_j\to u$ strongly on $E$. Thus $\Gamma$ is a topological embedding. If $\Gamma(u_j)\to T$ in $\Aut(\Omega_E,\gamma_E)$, then $U_{\Gamma(u_j)}$ and $U_{\Gamma(u_j)}^{-1}$ converge strongly to $U_T$ and $U_{T^{-1}}$; both limits preserve the closed real subspace $W(E)$, so $u\coloneqq W^{-1}U_TW\in\Orth(E)$ and $U_T=U_{\Gamma(u)}$ on $W(E)$, hence $T=\Gamma(u)$ since $W(E)$ generates the measure algebra. Thus $\Gamma(\Orth(E))$ is closed.

Assertion~(i) is immediate since $W(v)\sim\mathcal{N}(0,1)$ for any unit vector $v\in E$, and~(ii) follows by choosing an orthonormal basis adapted to $E_1\oplus E_2$. For~(iii), suppose $\rho$ has no nonzero finite-dimensional invariant subspace; then its complexification $\rho_\C$ has none either (if $V\subseteq E_\C$ is finite-dimensional and $\rho_\C$-invariant, its real and imaginary parts span a finite-dimensional $\rho$-invariant subspace of $E$). We recall why the tensor product $\pi_1\otimes\pi_2$ of two unitary representations on Hilbert spaces $H_1,H_2$ has no nonzero finite-dimensional invariant subspace whenever $\pi_1$ has none: identifying $H_1\widehat{\otimes}H_2$ with the space of Hilbert--Schmidt operators from the conjugate space $\overline{H_2}$ to $H_1$ (under which $(\pi_1\otimes\pi_2)(g)$ acts by $T\mapsto\pi_1(g)T\overline{\pi_2(g)}^{\,*}$, where $\overline{\pi_2}$ is the conjugate representation on $\overline{H_2}$), any finite-dimensional invariant subspace $V$ with orthonormal basis $T_1,\dots,T_d$ defines a positive compact operator $A=\sum_{j=1}^d T_jT_j^*$ on $H_1$ that is independent of the chosen orthonormal basis of $V$, hence commutes with $\pi_1(G)$. If $V\neq\{0\}$, then $\Tr(A)=d>0$, so by the spectral theorem for compact self-adjoint operators, $A$ has a positive eigenvalue whose eigenspace is a nonzero finite-dimensional $\pi_1(G)$-invariant subspace of $H_1$, a contradiction. For each $n\ge 2$, the $n$-th chaos $\cH_n$ is an invariant subspace of $E_\C\widehat{\otimes}E_\C^{\otimes(n-1)}$, so applying this fact with $\pi_1=\rho_\C$ and $\pi_2=\rho_\C^{\otimes(n-1)}$ shows that $\cH_n$ has no nonzero finite-dimensional invariant subspace (and the case $n=1$ is $\rho_\C$ itself). If $V\subseteq L^2_0(\Omega_E,\gamma_E)=\bigoplus_{n\ge 1}\cH_n$ is a finite-dimensional invariant subspace, then for every $n\ge 1$ the orthogonal projection of $V$ onto $\cH_n$ is a finite-dimensional invariant subspace of $\cH_n$ (since the chaos projections commute with the Koopman representation), hence trivial; thus $V=\{0\}$. Therefore $\Gamma\circ\rho$ is weakly mixing, and in particular ergodic.
\end{proof}

Our fourth ingredient shows that in the Gaussian realization of a complex Hilbert space $\cH$, a finite-rank orthogonal projection $P$ of rank $N\ge 2$ defines a natural half-set $A$ whose displacement by a unitary $u\in\Unit(\cH)$ is controlled by the normalized Hilbert--Schmidt distance $\|uPu^*-P\|_\HS/\sqrt{N}$.

\begin{lemma}[Gaussian half-set estimate for finite-rank projections]\label{lem:half-set}
Let $\cH$ be a separable complex Hilbert space, regarded as the real Hilbert space $\cH_\R$ with inner product $\operatorname{Re}\langle\cdot,\cdot\rangle$, and let $W:\cH_\R\to L^2(\Omega,\gamma;\R)$ and $\Gamma:\Orth(\cH_\R)\to\Aut(\Omega,\gamma)$ be its Gaussian realization from Lemma~\ref{lem:gaussian-realization}. For every orthogonal projection $P$ on $\cH$ of finite rank $N\ge 2$, there exists a measurable set $A\subseteq\Omega$ with $\gamma(A)=1/2$ such that for every unitary operator $u\in\Unit(\cH)$,
\begin{equation}\label{eq:half-set-bound}
\gamma\bigl(A\symdiff\Gamma(u)A\bigr)
\le 3\left(\frac{\|uPu^*-P\|_\HS}{\sqrt{N}}\right)^{2/3}.
\end{equation}
\end{lemma}

\begin{proof}
Define $Z:\cH\to L^2(\Omega,\gamma;\C)$ by
\[
Z(v)=\frac{W(v)-iW(iv)}{\sqrt{2}}.
\]
Then $Z(iv)=(W(iv)+iW(v))/\sqrt{2}=iZ(v)$, so $Z$ is complex-linear, and the real and imaginary parts of $\{Z(v):v\in\cH\}$ are jointly centered Gaussian. Using $\E[W(v)W(w)]=\operatorname{Re}\langle v,w\rangle$, $\operatorname{Re}\langle iv,iw\rangle=\operatorname{Re}\langle v,w\rangle$, and $\operatorname{Re}\langle v,iw\rangle=-\operatorname{Re}\langle iv,w\rangle=\operatorname{Im}\langle v,w\rangle$ (with inner product linear in the first variable), a direct calculation yields
\[
\E\bigl[Z(v)\overline{Z(w)}\bigr]=\langle v,w\rangle,
\qquad
\E\bigl[Z(v)Z(w)\bigr]=0
\qquad(v,w\in\cH).
\]
In particular, for any orthonormal family $(w_j)$ in $\cH$, the variables $Z(w_j)$ are independent standard complex Gaussians (their real and imaginary parts are independent $\mathcal{N}(0,1/2)$ variables), so $|Z(w_j)|^2$ are independent exponential random variables of mean~$1$ and variance~$1$.

For any finite-rank self-adjoint operator $B=\sum_j\lambda_j\langle\cdot,w_j\rangle w_j$ on $\cH$ (where $(w_j)$ is a finite orthonormal family of eigenvectors with nonzero real eigenvalues $\lambda_j\in\R\setminus\{0\}$, and the empty sum corresponds to $B=0$), define the real quadratic form
\[
Q_B=\sum_j\lambda_j|Z(w_j)|^2.
\]
To see that $Q_B$ is independent of the spectral decomposition and real-linear in $B$, let $V\subseteq\cH$ be any finite-dimensional subspace containing $\operatorname{ran}(B)$, pick an orthonormal basis $(e_k)_{k=1}^d$ of $V$, put $z_k=Z(e_k)$, and write $[B]_{k\ell}=\langle Be_\ell,e_k\rangle$. Because each $w_j$ lies in $\operatorname{ran}(B)\subseteq V$, expanding $w_j=\sum_k a_{kj}e_k$ gives $[B]_{k\ell}=\sum_j\lambda_ja_{kj}\overline{a_{\ell j}}$ and $Z(w_j)=\sum_k a_{kj}z_k$, whence
\[
Q_B=\sum_j\lambda_j\Bigl|\sum_k a_{kj}z_k\Bigr|^2
=\sum_{k,\ell=1}^d [B]_{k\ell}z_k\overline{z_\ell}.
\]
This shows that $Q_B$ is independent of the spectral decomposition, and choosing $V$ to contain $\operatorname{ran}(B_1)+\operatorname{ran}(B_2)$ shows that $B\mapsto Q_B$ is real-linear; in particular, $Q_{uPu^*}-Q_P=Q_{uPu^*-P}$. Moreover, from the spectral representation of $B$ and independence of the $|Z(w_j)|^2$,
\[
\E[Q_B]=\sum_j\lambda_j=\Tr(B),
\qquad
\Var(Q_B)=\sum_j\lambda_j^2=\|B\|_\HS^2.
\]

Now let $P$ be an orthogonal projection of rank $N\ge 2$. Then $Q_P$ is a sum of $N$ independent mean-one exponential random variables, so it follows the $\operatorname{Gamma}(N,1)$ distribution with density $p_N(x)=x^{N-1}e^{-x}/(N-1)!$ ($x>0$). Let $m_N$ be the median of $\operatorname{Gamma}(N,1)$ and set $A=\{Q_P>m_N\}$; because the distribution is continuous, $\gamma(A)=1/2$. For any unitary $u\in\Unit(\cH)$, complex-linearity of $u$ and~\eqref{eq:gaussian-intertwine} give $Z(v)\circ\Gamma(u)^{-1}=Z(uv)$. If $(w_j)_{j=1}^N$ is an orthonormal basis of $P\cH$, then $(uw_j)_{j=1}^N$ is an orthonormal basis of $uPu^*\cH$, so $Q_P\circ\Gamma(u)^{-1}=Q_{uPu^*}$, and hence
\[
\one_{\Gamma(u)A}=\one_A\circ\Gamma(u)^{-1}=\one_{\{Q_{uPu^*}>m_N\}}.
\]

Set $\Delta\coloneqq\|uPu^*-P\|_\HS/\sqrt{N}$. If $\Delta=0$, then $uPu^*=P$ and $\gamma(A\symdiff\Gamma(u)A)=0$. Assume $\Delta>0$ and let $t>0$. On the event $A\symdiff\Gamma(u)A$, the threshold $m_N$ lies between $Q_P$ and $Q_{uPu^*}$, so either $|Q_P-m_N|\le t$ or $|Q_{uPu^*}-Q_P|>t$. The density $p_N(x)$ attains its maximum at $x=N-1$, where Stirling's inequality $(N-1)!\ge\sqrt{2\pi(N-1)}\,((N-1)/e)^{N-1}$ (for $N\ge 2$) gives
\[
p_N(x)\le p_N(N-1)=\frac{(N-1)^{N-1}e^{-(N-1)}}{(N-1)!}\le\frac{1}{\sqrt{2\pi(N-1)}}\le\frac{1}{\sqrt{\pi N}},
\]
so $\gamma(|Q_P-m_N|\le t)\le 2t/\sqrt{\pi N}$. On the other hand, $Q_{uPu^*}-Q_P=Q_{uPu^*-P}$ has mean $\Tr(uPu^*-P)=0$ and variance $\|uPu^*-P\|_\HS^2=N\Delta^2$, so Chebyshev's inequality gives $\gamma(|Q_{uPu^*}-Q_P|>t)\le N\Delta^2/t^2$. Combining both bounds and choosing $t=\sqrt{N}\,\Delta^{2/3}$ yields
\[
\gamma\bigl(A\symdiff\Gamma(u)A\bigr)
\le\frac{2t}{\sqrt{\pi N}}+\frac{N\Delta^2}{t^2}
=\left(\frac{2}{\sqrt{\pi}}+1\right)\Delta^{2/3}
\le 3\Delta^{2/3},
\]
since $2/\sqrt{\pi}+1<3$.
\end{proof}

\subsection*{The dyadic-energy L\'evy group \texorpdfstring{$G_w$}{Gw}}

We now build a family of monothetic abelian L\'evy groups $G_w$ parameterized by a weight sequence $w=(w_m)_{m\ge 0}$. The group is obtained by completing the dyadic step functions $[0,1)\to\T$ under an invariant Hilbert-space metric that penalizes oscillation at dyadic scale $2^{-m}$ with weight $w_m$. Two competing growth conditions govern $w_m$: slow cumulative growth ($2^{-n/2}\sum_{m<n}w_m\to 0$) ensures concentration of measure (making $G_w$ a L\'evy group), while divergence ($w_m\to\infty$) forces elements in any metric ball to be uniformly close to their dyadic averages $E_nf$ (which will destroy uniform whirliness via Lemma~\ref{lem:half-set}). Both conditions hold simultaneously, for example, for $w_m=m+1$ or $w_m=2^{\alpha m}$ ($0<\alpha<1/2$).

Let $\cD_m$ denote the partition of $[0,1)$ into the $2^m$ half-open dyadic intervals $[j2^{-m},(j+1)2^{-m})$ ($0\le j<2^m$), let $E_m$ be the conditional expectation operator onto $\sigma(\cD_m)$ on $L^2([0,1);\C)$, and let $K_n$ be the group of $\sigma(\cD_n)$-measurable functions $[0,1)\to\T$ under pointwise multiplication. Then $K_n\cong\T^{2^n}$, $K_0\le K_1\le\cdots$, and we set $K_*=\bigcup_{n=0}^\infty K_n$.

\begin{proposition}[The dyadic-energy L\'evy group]\label{prop:dyadic-group}
Let $w=(w_m)_{m\ge 0}$ be a sequence of positive real numbers satisfying
\begin{equation}\label{eq:weight-conditions}
\lim_{n\to\infty}2^{-n/2}\sum_{m=0}^{n-1}w_m=0.
\end{equation}
On $K_*$, define
\begin{equation}\label{eq:Dw-def}
D_w(f,g)^2=\|f-g\|_2^2+\sum_{m=0}^\infty w_m\|f\bar{g}-E_m(f\bar{g})\|_2^2.
\end{equation}
Then $D_w$ is an invariant metric on $K_*$, and its completion $G_w$ is a nondiscrete, abelian, monothetic L\'evy group with the following properties:
\begin{enumerate}[label=(\roman*)]
\item $G_w$ admits a continuous injective homomorphism into $L^0([0,1),\T)$ (circle-valued measurable functions modulo null sets, equipped with the topology of convergence in measure), and~\eqref{eq:Dw-def} holds for all $f,g\in G_w$; in particular,
\[
\|f-E_nf\|_2^2\le\frac{D_w(f,1)^2}{w_n}
\qquad\text{for all }f\in G_w,\ n\ge 0.
\]
\item There exist a separable real Hilbert space $\cK$ and a map $b:G_w\to\cK$ such that $D_w(f,g)=\|b(f)-b(g)\|_\cK$ for all $f,g\in G_w$.
\item The topological generators of $G_w$ form a dense $G_\delta$ subset of $G_w$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: Hilbert embedding, metric structure, and~(i)--(ii).}
For each $m\ge 0$, let $\lambda_m$ be the Borel probability measure on $[0,1)^2$ supported on $\bigcup_{I\in\cD_m}(I\times I)$ with density $2^m$ relative to planar Lebesgue measure (equivalently, $\lambda_m$ chooses an interval $I\in\cD_m$ uniformly and then picks $(x,y)$ uniformly and independently in $I\times I$). Both marginals of $\lambda_m$ are Lebesgue measure on $[0,1)$. For any $f\in L^0([0,1),\T)$, define $\Phi_f(x,y)=f(x)\overline{f(y)}$. Then for any $f,g\in L^0([0,1),\T)$, writing $h=f\bar{g}$ (so $|h|=1$), we have
\[
\int_{[0,1)^2}\Phi_h\,d\lambda_m
=\sum_{I\in\cD_m}2^{-m}\left|\frac{1}{|I|}\int_I h(x)\,dx\right|^2
=\|E_m h\|_2^2,
\]
and therefore, since $E_m$ is an orthogonal projection and $\|h\|_2=1$,
\[
\|\Phi_f-\Phi_g\|_{L^2(\lambda_m)}^2
=\int_{[0,1)^2}\bigl(2-2\operatorname{Re}\Phi_h\bigr)\,d\lambda_m
=2\bigl(1-\|E_mh\|_2^2\bigr)
=2\|h-E_mh\|_2^2.
\]
Let $\cK=L^2([0,1);\C)\oplus\bigoplus_{m=0}^\infty L^2([0,1)^2,\lambda_m;\C)$, regarded as a separable real Hilbert space with inner product $\operatorname{Re}\langle\cdot,\cdot\rangle$. For $f\in K_*$, all but finitely many terms $f-E_mf$ vanish, and by the preceding identity $\|\Phi_f-1\|_{L^2(\lambda_m)}^2=2\|f-E_mf\|_2^2$, so
\[
b(f)\coloneqq\Bigl(f-1,\;\bigl(\sqrt{w_m/2}\,(\Phi_f-1)\bigr)_{m\ge 0}\Bigr)
\]
belongs to $\cK$, and $\|b(f)-b(g)\|_\cK^2=D_w(f,g)^2$. Hence $D_w$ is a metric on $K_*$, since the first coordinate separates functions modulo null sets. Because $|f|=|g|=1$ implies $\|f-g\|_2=\|f\bar{g}-1\|_2$,~\eqref{eq:Dw-def} shows that $D_w$ is invariant under multiplication and inversion (complex conjugation), whence $D_w(fg,f'g')\le D_w(f,f')+D_w(g,g')$. Thus multiplication and inversion extend continuously to the completion $G_w$ of $(K_*,D_w)$, making $G_w$ a complete abelian metric group.

On each $K_n$, all terms in~\eqref{eq:Dw-def} with $m\ge n$ vanish; the remaining finite sum is continuous for the compact torus topology on $K_n\cong\T^{2^n}$ and dominates the Hausdorff $L^2$-metric, so $D_w$ induces the compact torus topology on $K_n$. In particular, each $K_n$ is separable in $D_w$, so $K_*=\bigcup_{n=0}^\infty K_n$ is separable and $G_w$ is a Polish abelian group; moreover, $G_w\supseteq K_0\cong\T$ is nondiscrete.

If $(f_j)$ is a $D_w$-Cauchy sequence in $K_*$, then $(b(f_j))$ converges in $\cK$ to some vector $v=(v_*,(v_m)_{m\ge 0})$. From the first coordinate, $f_j\to f\coloneqq 1+v_*$ in $L^2([0,1);\C)$, so $|f|=1$ almost everywhere (passing to an almost-everywhere convergent subsequence). For each fixed $m\ge 0$, the bound $|\Phi_{f_j}(x,y)-\Phi_f(x,y)|\le |f_j(x)-f(x)|+|f_j(y)-f(y)|$ and the marginal property of $\lambda_m$ yield $\|\Phi_{f_j}-\Phi_f\|_{L^2(\lambda_m)}\le 2\|f_j-f\|_2\to 0$. Thus $v_m=\sqrt{w_m/2}\,(\Phi_f-1)$ for all $m$, so $v=b(f)\in\cK$. It follows that $G_w$ injects continuously into $L^0([0,1),\T)$ (with group operations agreeing with pointwise multiplication and conjugation), that $D_w(f,g)=\|b(f)-b(g)\|_\cK$ and~\eqref{eq:Dw-def} hold for all $f,g\in G_w$, and that dropping all terms except $m=n$ in $D_w(f,1)^2$ gives $\|f-E_nf\|_2^2\le D_w(f,1)^2/w_n$. This proves~(i) and~(ii).

\medskip
\noindent\emph{Step 2: $G_w$ is a L\'evy group.}
Put $N=2^n$ and $\Sigma_n=1+\sum_{m=0}^{n-1}w_m$. For $f,g\in K_n$ and $h=f\bar{g}$, we have $E_mh=h$ for all $m\ge n$, while for $m<n$ the orthogonal projection $E_m$ fixes constants, so $\|h-E_mh\|_2\le\|h-1\|_2=\|f-g\|_2$. Hence
\begin{equation}\label{eq:Kn-domination}
D_w(f,g)^2\le \Sigma_n\|f-g\|_2^2=\frac{\Sigma_n}{N}\sum_{j=1}^N|f_j-g_j|^2,
\end{equation}
where $f_1,\dots,f_N\in\T$ are the values of $f$ on the $N$ intervals of $\cD_n$. In particular, if $f,g\in K_n$ differ in at most $k$ coordinates, then $D_w(f,g)^2\le 4\Sigma_n k/N$.

Let $h_n$ be the normalized Haar measure on $K_n\cong\T^N$ (the product of $N$ uniform measures on $\T$). Let $A_n\subseteq K_n$ be Borel sets with $\liminf_{n\to\infty}h_n(A_n)>0$, so $h_n(A_n)\ge a>0$ for all sufficiently large $n$, and fix $\varepsilon>0$. For each such $n$, by inner regularity of $h_n$ choose a compact subset $C_n\subseteq A_n$ with $h_n(C_n)\ge a/2$, and let $L_n(x)$ be the Hamming distance from $x\in\T^N$ to $C_n$---the least number of coordinates of $x$ that must be changed to land in $C_n$. The function $L_n$ takes values in $\{0,1,\dots,N\}$, and for each integer $0\le k\le N$ the sublevel set $\{L_n\le k\}$ is a finite union of preimages $\pi_S^{-1}(\pi_S(C_n))$ under coordinate projections $\pi_S:\T^N\to\T^S$ ($|S|=N-k$), hence is closed (as $C_n$ is compact); thus $L_n$ is Borel measurable. Changing a single coordinate changes $L_n$ by at most $1$, and $L_n=0$ on $C_n$. Lemma~\ref{lem:efron-stein} therefore gives $\Var(L_n)\le N/4$ and
\[
h_n(L_n\ge k)\le\frac{N}{2ak^2}
\qquad\text{for every }k\ge 1.
\]
Put $k_n=\lfloor\varepsilon^2N/(5\Sigma_n)\rfloor$. By~\eqref{eq:weight-conditions}, $\Sigma_n/\sqrt{N}\to 0$, so $k_n/\sqrt{N}\to\infty$; in particular $k_n\ge 1$ for large $n$. Whenever $L_n(x)\le k_n$, there exists $y\in C_n\subseteq A_n$ differing from $x$ in at most $k_n$ coordinates, so by~\eqref{eq:Kn-domination} we have $D_w(x,y)^2\le 4\Sigma_n k_n/N\le\frac45\varepsilon^2<\varepsilon^2$, meaning $x\in B_{D_w}(A_n,\varepsilon)$. Therefore
\[
1-h_n\bigl(B_{D_w}(A_n,\varepsilon)\bigr)
\le h_n(L_n>k_n)\le\frac{N}{2ak_n^2}\longrightarrow 0
\qquad(n\to\infty).
\]
Thus $(K_n,D_w|_{K_n},h_n)$ is a L\'evy family. Since $D_w$ is a compatible invariant metric and $\bigcup_n K_n=K_*$ is dense in $G_w$, $G_w$ is a L\'evy group.

\medskip
\noindent\emph{Step 3: Topological generators form a dense $G_\delta$.}
Choose a countable dense sequence $(a_j)_{j\ge 1}$ in $K_*$. The set of topological generators of $G_w$ is
\[
\bigcap_{j,\ell\ge 1}\bigcup_{m\in\Z}\bigl\{t\in G_w:D_w(t^m,a_j)<1/\ell\bigr\}.
\]
Each union is open in $G_w$. To verify density, let $V\subseteq G_w$ be nonempty and open, and fix $j,\ell\ge 1$. Because $K_*$ is dense and the subgroups $K_n$ increase, there is $n$ such that $V\cap K_n\neq\emptyset$ and $a_j\in K_n$. Since $D_w$ induces the compact torus topology on $K_n\cong\T^{2^n}$, Kronecker's theorem implies that the elements of $K_n$ whose angular coordinates together with $2\pi$ are $\Q$-linearly independent are dense in $K_n$ and generate dense cyclic subgroups of $K_n$. Picking such an element $t\in V\cap K_n$, some integer power $t^m$ satisfies $D_w(t^m,a_j)<1/\ell$. By the Baire category theorem, the intersection is a dense $G_\delta$ subset of $G_w$, so $G_w$ is monothetic.
\end{proof}

\subsection*{Proof of Theorem~\ref{thm:not-uniform}}

We now combine Proposition~\ref{prop:dyadic-group} with Lemmas~\ref{lem:levy-no-fd}, \ref{lem:gaussian-realization}, and~\ref{lem:half-set} to construct the desired transformation $T$.

\begin{proof}[Proof of Theorem~\ref{thm:not-uniform}]
Fix any weight sequence $w=(w_m)_{m\ge 0}$ of positive real numbers satisfying~\eqref{eq:weight-conditions} and $\lim_{n\to\infty}w_n=\infty$, for instance $w_m=m+1$, and let $G_w$ be the monothetic abelian L\'evy group of Proposition~\ref{prop:dyadic-group}.

\medskip
\noindent\emph{Step 1: A faithful orthogonal representation with no invariant vectors.}
By Proposition~\ref{prop:dyadic-group}(ii), $D_w(f,g)=\|b(f)-b(g)\|_\cK$ for a map $b:G_w\to\cK$ into a real Hilbert space. Following Schoenberg~\cite{Schoenberg1938}, consider the kernel
\[
k(f,g)=e^{-D_w(f,g)^2}
=e^{-\|b(f)\|_\cK^2}\,e^{-\|b(g)\|_\cK^2}\sum_{r=0}^\infty\frac{2^r}{r!}\,\langle b(f),b(g)\rangle_\cK^r
\qquad(f,g\in G_w).
\]
For every $r\ge 0$, $\langle b(f),b(g)\rangle_\cK^r=\langle b(f)^{\otimes r},b(g)^{\otimes r}\rangle_{\cK^{\otimes r}}$ is positive definite, so $k$ is a \emph{positive definite kernel} on $G_w$ (meaning $\sum_{j,\ell=1}^m c_j c_\ell k(f_j,f_\ell)\ge 0$ for all finite tuples $f_1,\dots,f_m\in G_w$ and $c_1,\dots,c_m\in\R$). Let $F$ be the real Hilbert space obtained by completing the linear span of formal symbols $\{v_g:g\in G_w\}$ with inner product $\langle v_f,v_g\rangle=k(f,g)$, modulo null vectors. By invariance of $D_w$, the formula $\rho(a)v_g=v_{ag}$ defines an orthogonal representation $\rho:G_w\to\Orth(F)$. For every $h\in G_w$,
\[
\|\rho(g)v_h-v_h\|^2=2\bigl(1-e^{-D_w(g,1)^2}\bigr),
\]
so $\rho$ is strongly continuous on the dense span of $\{v_g\}$ and hence on $F$; moreover $F$ is separable because $g\mapsto v_g$ is continuous and $G_w$ is separable.

Let $F_0\subseteq F$ be the orthogonal complement of the subspace of $\rho(G_w)$-invariant vectors, let $\rho_0:G_w\to\Orth(F_0)$ be the restriction of $\rho$, and let $v_0$ be the orthogonal projection of $v_1$ onto $F_0$. Because $\rho(g)$ fixes $v_1-v_0$, we have $\rho_0(g)v_0-v_0=\rho(g)v_1-v_1$, and therefore
\begin{equation}\label{eq:rho0-embedding}
\|\rho_0(g)v_0-v_0\|^2=2\bigl(1-e^{-D_w(g,1)^2}\bigr)
\qquad\text{for all }g\in G_w.
\end{equation}
By construction, $\rho_0$ has no nonzero invariant vector.

\medskip
\noindent\emph{Step 2: The multiplication representation and Gaussian near-action.}
Let $\cH=L^2([0,1);\C)$, and for $f\in G_w\subseteq L^0([0,1),\T)$ let $M_f\in\Unit(\cH)$ be the unitary multiplication operator $(M_f\xi)(x)=f(x)\xi(x)$. As $D_w(f,1)\to 0$, we have $\|f-1\|_2\to 0$, so $M_f\xi\to\xi$ in $\cH$ for every bounded $\xi\in\cH$ and hence for all $\xi\in\cH$; thus $M:G_w\to\Unit(\cH)$ is strongly continuous. Since the constant function $-1\in K_0\le G_w$ satisfies $M_{-1}=-I$, the realified orthogonal representation $M_\R:G_w\to\Orth(\cH_\R)$ has no nonzero invariant vector.

Consider the orthogonal direct sum $\pi=\rho_0\oplus M_\R$ on $E=F_0\oplus\cH_\R$, and let
\[
\alpha=\Gamma\circ\pi:G_w\longrightarrow\Aut(\Omega,\gamma)
\]
be its Gaussian realization given by Lemma~\ref{lem:gaussian-realization}. Since $\pi$ has no nonzero invariant vector and $G_w$ is a L\'evy group, Lemma~\ref{lem:levy-no-fd} shows that $\pi$ has no nonzero finite-dimensional invariant subspace. By Lemma~\ref{lem:gaussian-realization}, $(\Omega,\gamma)$ is a standard atomless probability space, $\alpha$ is weakly mixing (hence ergodic), and $\alpha$ is the independent product of the Gaussian factors of $\rho_0$ and $M_\R$. Since $G_w$ is a L\'evy group, Theorem~\ref{thm:gtw-levy-whirly} implies that the near-action $\alpha$ is whirly.

Moreover, $\alpha:G_w\to\Aut(\Omega,\gamma)$ is a topological group embedding with closed image. Indeed, by~\eqref{eq:gaussian-intertwine} and~\eqref{eq:rho0-embedding},
\[
\|U_{\alpha(g)}W(v_0)-W(v_0)\|_2^2
=\|\rho_0(g)v_0-v_0\|^2
=2\bigl(1-e^{-D_w(g,1)^2}\bigr)
\qquad(g\in G_w).
\]
Thus $\alpha$ is injective, and $\alpha(g_j)\to\Id$ in $\Aut(\Omega,\gamma)$ forces $D_w(g_j,1)\to 0$; combined with continuity of $\alpha$, this shows that $\alpha$ is a homeomorphism onto its image. If $(\alpha(g_j))$ converges in $\Aut(\Omega,\gamma)$, then $\alpha(g_j^{-1}g_k)\to\Id$ as $j,k\to\infty$, so $D_w(g_j,g_k)\to 0$; by completeness of $G_w$, $(g_j)$ converges to some $g\in G_w$, and $\alpha(g_j)\to\alpha(g)$. Hence $\alpha(G_w)$ is closed in $\Aut(\Omega,\gamma)$.

\medskip
\noindent\emph{Step 3: Uniformly almost-invariant half-sets on $D_w$-balls.}
For each $n\ge 1$, put $N=2^n\ge 2$ and let $P_n$ be the rank-$N$ orthogonal projection of $\cH=L^2([0,1);\C)$ onto the $\sigma(\cD_n)$-measurable step functions. In the orthonormal basis $e_I=2^{n/2}\one_I$ ($I\in\cD_n$) of $P_n\cH$, the operator $P_nM_fP_n$ is diagonal with entries $\langle M_fe_I,e_I\rangle=|I|^{-1}\int_I f(x)\,dx$, so $\|P_nM_fP_n\|_\HS^2=N\|E_nf\|_2^2$. Consequently, for every $f\in G_w$ with $D_w(f,1)<1$, Proposition~\ref{prop:dyadic-group}(i) gives
\begin{align*}
\|M_fP_nM_f^*-P_n\|_\HS^2
&=\Tr\bigl((M_fP_nM_f^*-P_n)^2\bigr)
=2N-2\Tr(M_fP_nM_f^*P_n)\\
&=2N-2\|P_nM_fP_n\|_\HS^2
=2N\bigl(1-\|E_nf\|_2^2\bigr)
=2N\|f-E_nf\|_2^2
\le\frac{2N}{w_n}.
\end{align*}
Applying Lemma~\ref{lem:half-set} to the projection $P_n$ on the Gaussian factor $(\Omega_{\cH_\R},\gamma_{\cH_\R})$ of $M_\R$ yields a measurable set $\widetilde{A}_n\subseteq\Omega_{\cH_\R}$ with $\gamma_{\cH_\R}(\widetilde{A}_n)=1/2$. Pulling it back to $A_n\coloneqq\Omega_{F_0}\times\widetilde{A}_n\subseteq\Omega=\Omega_{F_0}\times\Omega_{\cH_\R}$ gives $\gamma(A_n)=1/2$ and, since $\alpha(f)=\Gamma(\rho_0(f))\times\Gamma(M_f)$,
\begin{equation}\label{eq:unif-almost-inv}
\begin{aligned}
\sup_{D_w(f,1)<1}\gamma\bigl(A_n\symdiff\alpha(f)A_n\bigr)
&=\sup_{D_w(f,1)<1}\gamma_{\cH_\R}\bigl(\widetilde{A}_n\symdiff\Gamma(M_f)\widetilde{A}_n\bigr)\\
&\le 3\left(\frac{\sqrt{2}}{\sqrt{w_n}}\right)^{2/3}
=3\cdot 2^{1/3}\,w_n^{-1/3}\longrightarrow 0
\qquad(n\to\infty).
\end{aligned}
\end{equation}

\medskip
\noindent\emph{Step 4: Passing to a topological generator.}
By Proposition~\ref{prop:dyadic-group}(iii), $G_w$ has a topological generator $t\in G_w$. Set $(X,\mu)=(\Omega,\gamma)$ and $T=\alpha(t)\in\Aut(X,\mu)$. Since $\alpha$ is a topological embedding with closed image, the cyclic closure of $T$ is $\Lambda(T)=\overline{\{\alpha(t^m):m\in\Z\}}=\alpha(G_w)$, and $\alpha:G_w\to\Lambda(T)$ is a topological group isomorphism. Thus $\Lambda(T)$ is a L\'evy group, and its natural near-action is isomorphic to $\alpha$, hence whirly.

To see that $T$ is rigid, observe that if $1$ were isolated in $\{t^m:m\in\Z\}$, then $\{t^m:m\in\Z\}$ would be a discrete---hence closed---subgroup of $G_w$, forcing $G_w=\{t^m:m\in\Z\}$ to be countable, which contradicts $K_0\cong\T\subseteq G_w$. Hence there is a sequence of pairwise distinct nonzero integers $m_j$ with $t^{m_j}\to 1$; passing to a subsequence with $|m_j|\to\infty$ and replacing $m_j$ by $|m_j|$ (using $D_w(t^{-m},1)=D_w(t^m,1)$) yields a sequence $n_j\to\infty$ with $t^{n_j}\to 1$, so $T^{n_j}\to\Id$ in $\Aut(X,\mu)$. Thus $T$ is rigid, and by Lemma~\ref{lem:monothetic-bridge}(iii) it is whirly.

Finally, because $\alpha$ is a topological embedding, there exists a weak identity neighborhood $U\subseteq\Aut(X,\mu)$ such that $\alpha(G_w)\cap U\subseteq\alpha\bigl(\{f\in G_w:D_w(f,1)<1\}\bigr)$. For each $n\ge 1$, take $A_n$ from Step~3 and $B_n=X\setminus A_n$, so $\mu(A_n)=\mu(B_n)=1/2$. Whenever $T^m=\alpha(f)\in U$, we have $D_w(f,1)<1$ and $T^mA_n\cap B_n=T^mA_n\setminus A_n\subseteq T^mA_n\symdiff A_n$, so~\eqref{eq:unif-almost-inv} yields
\[
\sup_{m\in\Z:\,T^m\in U}\mu(T^mA_n\cap B_n)
\le\sup_{D_w(f,1)<1}\mu\bigl(A_n\symdiff\alpha(f)A_n\bigr)
\longrightarrow 0
\qquad(n\to\infty).
\]
Hence $\inf_{\mu(A)=\mu(B)=1/2}\sup_{m\in\Z:\,T^m\in U}\mu(T^mA\cap B)=0$, and $T$ is not uniformly whirly.
\end{proof}

\section{Loss of uniform whirliness under independent squares}\label{sec:square}

In contrast to Corollary~\ref{cor:whirly-products}, uniform whirliness does not pass to independent products, even to the independent square of a single near-action. We first record two auxiliary lemmas: one for selecting a small base subset carrying a proportional share of given fiber densities, and one extracting a quantitative hitting bound from ergodicity of any group action.

\begin{lemma}[Simultaneous subset selection]\label{lem:selection}
Let $(Y,\nu)$ be a standard atomless probability space, let $f_1,\dots,f_r:Y\to[0,1]$ be measurable functions with positive integrals $\alpha_j=\int_Y f_j\,d\nu>0$, and let $t,\delta\in(0,1)$. Then there exists a measurable set $S\subseteq Y$ such that
\[
\nu(S)\le(1+\delta)t
\qquad\text{and}\qquad
\int_S f_j\,d\nu\ge(1-\delta)t\alpha_j
\quad\text{for all }1\le j\le r.
\]
\end{lemma}

\begin{proof}
Because $(Y,\nu)$ is atomless, for each integer $k\ge 1$ we may partition $Y$ into $k$ measurable sets $Y_1,\dots,Y_k$ of measure $1/k$. Let $\xi_1,\dots,\xi_k$ be independent Bernoulli random variables with $\Prob(\xi_i=1)=t$, and form the random measurable set $S=\bigcup_{i:\,\xi_i=1}Y_i$. For any measurable function $f:Y\to[0,1]$ with integral $\alpha=\int_Y f\,d\nu>0$ (including $f\equiv 1$ with $\alpha=1$), the random variable $Z_f=\int_S f\,d\nu=\sum_{i=1}^k \xi_i\int_{Y_i}f\,d\nu$ has expectation $\E[Z_f]=t\alpha$ and variance
\[
\Var(Z_f)=t(1-t)\sum_{i=1}^k\Bigl(\int_{Y_i}f\,d\nu\Bigr)^2
\le\frac14\sum_{i=1}^k\frac{1}{k^2}=\frac{1}{4k}.
\]
By Chebyshev's inequality, $\Prob(|Z_f-t\alpha|>\delta t\alpha)\le(4k\delta^2 t^2\alpha^2)^{-1}\to 0$ as $k\to\infty$. Applying a union bound over the $r+1$ functions $1,f_1,\dots,f_r$, we find that for sufficiently large $k$ the desired inequalities hold simultaneously with positive probability.
\end{proof}

\begin{remark}
By Lyapunov's convexity theorem for atomless vector measures, one can in fact achieve exact equality $\nu(S)=t$ and $\int_S f_j\,d\nu=t\alpha_j$; the probabilistic proof above suffices for our purposes.
\end{remark}

The next lemma is a standard consequence of the Alaoglu--Birkhoff mean ergodic principle~\cite{AlaogluBirkhoff1940}, valid for an arbitrary ergodic group action with no amenability or topological assumptions.

\begin{lemma}[Ergodic hitting bound]\label{lem:ergodic-hit}
Let a group $L$ act by measure-preserving automorphisms on a probability space $(Z,\rho)$, and suppose the action is ergodic. Then for all measurable sets $A,B\subseteq Z$,
\[
\sup_{g\in L}\rho(A\cap gB)\ge\rho(A)\rho(B).
\]
\end{lemma}

\begin{proof}
Let $M\subseteq L^2(Z,\rho)$ be the closed convex hull of $\{U_g\one_B:g\in L\}$, where $U_g f=f\circ g^{-1}$. Because $M$ is a nonempty closed convex subset of the Hilbert space $L^2(Z,\rho)$, it contains a unique element $f_0$ of minimal norm. Each $U_g$ is unitary and maps $M$ onto itself, so $U_g f_0\in M$ has the same norm as $f_0$, forcing $U_g f_0=f_0$ for all $g\in L$. By ergodicity, $f_0$ is constant almost everywhere. Since $U_g$, convex combinations, and $L^2$-limits preserve the integral, every element of $M$ has integral $\rho(B)$, and hence $f_0=\rho(B)$ almost everywhere.

Set $s=\sup_{g\in L}\rho(A\cap gB)=\sup_{g\in L}\langle U_g\one_B,\one_A\rangle$. The half-space $\{f\in L^2(Z,\rho):\operatorname{Re}\langle f,\one_A\rangle\le s\}$ is closed and convex, and contains $\{U_g\one_B:g\in L\}$, so it contains $M$. Evaluating at $f_0=\rho(B)$ yields $\rho(A)\rho(B)=\langle f_0,\one_A\rangle\le s$.
\end{proof}

We now construct the near-action of Theorem~\ref{thm:nonuniform-square}, using the Cantor group $K=\{-1,1\}^\N$ as the fiber.

\begin{proof}[Proof of Theorem~\ref{thm:nonuniform-square}]
\emph{Step 1: The Polish group $G$.}
Let $(Y,\nu)$ be $[0,1)$ with Lebesgue measure, let $\mathcal{A}=\Aut(Y,\nu)$ with the weak topology, and let $K=\{-1,1\}^\N$ with the product topology, coordinatewise multiplication, and normalized Haar probability measure $m$ (the product of uniform measures on $\{-1,1\}$). Fix any sequence of positive weights $w_n\to\infty$ (for instance, $w_n=n$). Define
\[
C=\Bigl\{c=(c_n)_{n\ge 1}\in L^0(Y,\{-1,1\})^\N:\sum_{n=1}^\infty w_n\,\nu(\{c_n=-1\})<\infty\Bigr\},
\]
with coordinatewise multiplication and distance
\[
D(c,d)=\sum_{n=1}^\infty w_n\,\nu(\{c_n\neq d_n\}).
\]
For $c,d,h\in C$, because $\{c_n d_n=-1\}\subseteq\{c_n=-1\}\cup\{d_n=-1\}$ and $\{c_n\neq h_n\}\subseteq\{c_n\neq d_n\}\cup\{d_n\neq h_n\}$, $C$ is an abelian group (every element is its own inverse) and $D$ is a translation-invariant metric on $C$, making the group operations continuous. To verify completeness, let $(c^{(j)})$ be $D$-Cauchy. Each coordinate $(c^{(j)}_n)_j$ is Cauchy in $L^0(Y,\{-1,1\})$ under the complete metric $(a,b)\mapsto\nu(\{a\neq b\})$ and thus converges to some $c_n\in L^0(Y,\{-1,1\})$. For any fixed $j$ and $M$,
\[
\sum_{n=1}^M w_n\,\nu(\{c^{(j)}_n\neq c_n\})
=\lim_{k\to\infty}\sum_{n=1}^M w_n\,\nu(\{c^{(j)}_n\neq c^{(k)}_n\})
\le\limsup_{k\to\infty}D(c^{(j)},c^{(k)}).
\]
Letting $M\to\infty$ gives $\sum_{n=1}^\infty w_n\,\nu(\{c^{(j)}_n\neq c_n\})\le\limsup_{k\to\infty}D(c^{(j)},c^{(k)})<\infty$. Since $\{c_n=-1\}\subseteq\{c^{(j)}_n=-1\}\cup\{c^{(j)}_n\neq c_n\}$, it follows that $\sum_{n=1}^\infty w_n\,\nu(\{c_n=-1\})\le D(c^{(j)},1)+\limsup_{k\to\infty}D(c^{(j)},c^{(k)})<\infty$, so $c\in C$, and hence $D(c^{(j)},c)\le\limsup_{k\to\infty}D(c^{(j)},c^{(k)})\to 0$ as $j\to\infty$. Sequences $c\in C$ with $c_n=1$ for all sufficiently large $n$ and each $\{c_n=-1\}$ a finite union of rational intervals form a countable dense subset of $C$, so $(C,D)$ is a Polish group.

The group $\mathcal{A}=\Aut(Y,\nu)$ acts on $C$ by automorphisms $\beta_T(c)=c\circ T^{-1}$ (applied coordinatewise). Each $\beta_T$ is a $D$-isometry since $T$ preserves $\nu$. For fixed $c\in C$ and $\varepsilon>0$, choose $N$ so that $\sum_{n>N}w_n\nu(\{c_n=-1\})<\varepsilon/4$; then for any $T,T'\in\mathcal{A}$, writing $B_n=\{c_n=-1\}$,
\[
D(\beta_T(c),\beta_{T'}(c))
\le\sum_{n=1}^N w_n\,\nu(TB_n\symdiff T'B_n)+\frac{\varepsilon}{2},
\]
which is less than $\varepsilon$ whenever $T'$ lies in a sufficiently small weak neighborhood of $T$. Because $\beta_T$ is isometric, $(c,T)\mapsto\beta_T(c)$ is jointly continuous. Therefore the semidirect product $C\rtimes_\beta\mathcal{A}$, with multiplication $(c,T)(d,S)=(c\,(d\circ T^{-1}),TS)$, and the direct product
\[
G=(C\rtimes_\beta\mathcal{A})\times K
\]
are Polish groups.

\medskip
\noindent\emph{Step 2: The near-action on $X=Y\times K$.}
Equip $X=Y\times K$ with the product probability measure $\mu=\nu\times m$, a standard atomless probability space. Define the action of $g=(c,T,k)\in G$ on $(y,z)\in Y\times K$ by
\[
g\cdot(y,z)=\bigl(Ty,\;k\,c(Ty)\,z\bigr),
\]
where multiplication in the second coordinate is coordinatewise in $K$ (after choosing representatives of $T$ and the countably many $c_n$). This preserves $\mu$ because $T$ preserves $\nu$ and fiberwise translations preserve $m$. A direct check verifies the group law modulo null sets:
\[
(c,T,k)\cdot\bigl((d,S,k')\cdot(y,z)\bigr)
=\bigl(TSy,\;kk'\,c(TSy)\,d(Sy)\,z\bigr)
=\bigl(c\,(d\circ T^{-1}),\,TS,\,kk'\bigr)\cdot(y,z).
\]
To check continuity of $G\to\Aut(X,\mu)$, let $B\subseteq Y$ be measurable and let $Z\subseteq K$ be a cylinder depending only on coordinates $1,\dots,N$. For any $g=(c,T,k)\in G$ lying in the open identity neighborhood $\{k_1=\cdots=k_N=1\}$, the set $g(B\times Z)$ agrees with $(TB)\times Z$ outside $\{y\in Y:\exists\,j\le N,\ c_j(y)=-1\}\times K$, and hence
\[
\mu\bigl(g(B\times Z)\symdiff(B\times Z)\bigr)
\le\nu(TB\symdiff B)+\sum_{j=1}^N\nu(\{c_j=-1\})
\le\nu(TB\symdiff B)+\Bigl(\max_{1\le j\le N}w_j^{-1}\Bigr)D(c,1),
\]
which tends to $0$ as $g\to e$. Since finite disjoint unions of such cylinder sets approximate every measurable subset of $X$ in $\mu$-measure, $G\to\Aut(X,\mu)$ is continuous.

\medskip
\noindent\emph{Step 3: One copy of $X$ is uniformly whirly.}
Let $U\subseteq G$ be an identity neighborhood. By definition of the product topology on $G$, $U$ contains a box
\[
\{c\in C:D(c,1)<\varepsilon\}\times\cU(\cP,\eta)\times K_{>M},
\]
where $\varepsilon,\eta>0$, $\cP$ is a finite measurable partition of $Y$, $M\ge 0$ is an integer, and $K_{>M}=\{k\in K:k_1=\cdots=k_M=1\}$. Put $\Sigma_M=\sum_{j=1}^M w_j$ (with $\Sigma_0=0$) and choose $t\in(0,1/2)$ depending only on $U$ such that
\[
2\Sigma_M t<\varepsilon
\qquad\text{and}\qquad
4t<\eta.
\]

Now let $E,F\subseteq X$ be measurable sets with $\mu(E)=\alpha\in(0,1)$ and $\mu(F)=\beta\in(0,1)$. Define the fiber-mass functions $a,b:Y\to[0,1]$ by $a(y)=m(\{z\in K:(y,z)\in E\})$ and $b(y)=m(\{z\in K:(y,z)\in F\})$, so $\int_Y a\,d\nu=\alpha$ and $\int_Y b\,d\nu=\beta$. By Lemma~\ref{lem:selection} (with $\delta=1/2$), there exists a measurable set $S\subseteq Y$ with
\[
0<p\coloneqq\nu(S)\le 2t,
\qquad
\mu\bigl(E\cap(S\times K)\bigr)=\int_S a\,d\nu\ge\frac{t\alpha}{2},
\qquad
\mu\bigl(F\cap(S\times K)\bigr)=\int_S b\,d\nu\ge\frac{t\beta}{2}.
\]

Consider the subgroup $L_S\le G$ consisting of all $g=(c,T,k)\in G$ such that:
\begin{itemize}
\item $T\in\mathcal{A}$ is supported on $S$ ($Ty=y$ for almost every $y\notin S$);
\item $c_j=1$ almost everywhere off $S$ for $1\le j\le M$, and $c_j=1$ almost everywhere for $j>M$;
\item $k\in K_{>M}$.
\end{itemize}
Because such $T$ preserve $S$, $L_S$ is indeed a subgroup of $G$. Every $(c,T,k)\in L_S$ lies in $U$:
\[
D(c,1)=\sum_{j=1}^M w_j\,\nu(\{c_j=-1\})\le \Sigma_M p\le 2\Sigma_M t<\varepsilon,
\]
and for each $B\in\cP$ we have $B\symdiff TB=(B\cap S)\symdiff T(B\cap S)\subseteq S$, so
\[
\sum_{B\in\cP}\nu(B\symdiff TB)
\le\sum_{B\in\cP}\bigl(\nu(B\cap S)+\nu(T(B\cap S))\bigr)
=2\nu(S)=2p\le 4t<\eta.
\]
Thus $L_S\subseteq U$.

The set $S\times K$ is $L_S$-invariant, and we claim that $L_S$ acts ergodically on $(S\times K,p^{-1}\mu)$. For any $r\in K$, define $c\in C$ by setting $c_j=r_j$ on $S$ and $1$ off $S$ for $1\le j\le M$, and $c_j=1$ for $j>M$; define $k\in K_{>M}$ by $k_j=r_j$ for $j>M$. Then $(c,\Id,k)\in L_S$ acts on $S\times K$ as the constant fiber translation $(y,z)\mapsto(y,rz)$. Consequently, for any $L_S$-invariant function $f\in L^2(S\times K,p^{-1}\mu)$ and every $r\in K$, we have $f(y,rz)=f(y,z)$ for $(p^{-1}\mu)$-almost every $(y,z)\in S\times K$; applying Fubini's theorem to $(r,y,z)\mapsto f(y,rz)$ on $K\times(S\times K)$ shows that $f(y,z)=\int_K f(y,rz)\,dm(r)=\int_K f(y,u)\,dm(u)$ almost everywhere, so $f$ depends only on $y$. Since $L_S$ also contains all automorphisms of $Y$ supported on $S$---which act ergodically on the atomless space $(S,p^{-1}\nu)$---$f$ is constant almost everywhere on $S\times K$.

Applying Lemma~\ref{lem:ergodic-hit} to $L_S$ on $(S\times K,p^{-1}\mu)$ with the sets $E\cap(S\times K)$ and $F\cap(S\times K)$ and multiplying through by $p$ yields
\begin{align*}
\sup_{g\in U}\mu(E\cap gF)
&\ge\sup_{g\in L_S}\mu\bigl(E\cap gF\cap(S\times K)\bigr)\\
&\ge\frac{\mu(E\cap(S\times K))\,\mu(F\cap(S\times K))}{p}
\ge\frac{(t\alpha/2)(t\beta/2)}{2t}
=\frac{t\alpha\beta}{8}.
\end{align*}
Because $t$ depends only on $U$, we obtain $\kappa_U^X(\alpha,\beta)\ge t\alpha\beta/8>0$. Thus the near-action on $(X,\mu)$ is uniformly whirly.

\medskip
\noindent\emph{Step 4: The independent square $X\times X$ fails to be uniformly whirly.}
Let $V=\{(c,T,k)\in G:D(c,1)<1\}$, an open identity neighborhood of $G$. Write points of $X\times X$ as $((y,z),(y',z'))$. For each $n\ge 1$, define the relative sign $r_n((y,z),(y',z'))=z_n z_n'\in\{-1,1\}$ and put $E_n=\{r_n=1\}$ and $F_n=\{r_n=-1\}=(X\times X)\setminus E_n$. Under $\mu\times\mu$, $z_n$ and $z_n'$ are independent uniform signs, so $(\mu\times\mu)(E_n)=(\mu\times\mu)(F_n)=1/2$.

For any $g=(c,T,k)\in G$ acting diagonally on $X\times X$, the global rotation factor $k_n\in\{-1,1\}$ satisfies $k_n^2=1$ and therefore cancels:
\[
r_n\bigl(g(y,z),g(y',z')\bigr)
=\bigl(k_nc_n(Ty)z_n\bigr)\bigl(k_nc_n(Ty')z_n'\bigr)
=c_n(Ty)\,c_n(Ty')\,r_n\bigl((y,z),(y',z')\bigr).
\]
Hence a point $((y,z),(y',z'))$ lies in $g^{-1}E_n\symdiff E_n$ if and only if $c_n(Ty)c_n(Ty')=-1$, which forces at least one of $c_n(Ty)$ or $c_n(Ty')$ to equal $-1$. By the union bound and $\nu$-invariance of $T$,
\[
(\mu\times\mu)(E_n\symdiff gE_n)
=(\mu\times\mu)(g^{-1}E_n\symdiff E_n)
\le 2\nu(\{c_n\circ T=-1\})
=2\nu(\{c_n=-1\}).
\]
Since $(\mu\times\mu)(E_n)=(\mu\times\mu)(gE_n)=1/2$ and $F_n=E_n^c$, we have $(\mu\times\mu)(E_n\cap gF_n)=(\mu\times\mu)(E_n\setminus gE_n)=\frac12(\mu\times\mu)(E_n\symdiff gE_n)$. For every $g=(c,T,k)\in V$, it follows that
\[
(\mu\times\mu)(E_n\cap gF_n)
\le\nu(\{c_n=-1\})
\le\frac{D(c,1)}{w_n}
<\frac{1}{w_n}.
\]
Taking the supremum over $g\in V$ and letting $n\to\infty$ (using $w_n\to\infty$) yields $\kappa_V^{X\times X}(1/2,1/2)=0$. Thus the diagonal near-action on $X\times X$ is not uniformly whirly, even though it is whirly by Corollary~\ref{cor:whirly-products}.
\end{proof}


\end{document}